\documentclass[11pt]{article}
\usepackage{authblk}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{tikz}
\usepackage{cite}
\usepackage[unicode,colorlinks=true,linkcolor=red,citecolor=blue,urlcolor=blue,bookmarksnumbered]{hyperref}
\allowdisplaybreaks

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}
\newtheorem{claim}{Claim}

\newcommand{\av}{\operatorname{Av}}
\newcommand{\ind}{\mathbf 1}
\usepackage[noesvect,tikz]{overarrows}
\NewOverArrowCommand[tikz]{\PathArrow}{min length=15.6,shift left=3,shift right=.68,
  space before arrow=-.062em,space after arrow=.072em,
  arrows={-Classical TikZ Rightarrow[length=0pt 4.8,width=0pt 8.9]}}
\newcommand{\PP}{\PathArrow*{P}}
\hypersetup{pdftitle={A sharp Ramsey threshold for oriented trees in tournaments}}

\title{\bf \Large A sharp Ramsey threshold for oriented trees in tournaments}
\author{Junying Lu$^1$}
\author{Yaojun Chen$^{2,}$\thanks{Corresponding author. Email: yaojunc@nju.edu.cn}}
\affil{\small $^1$School of Mathematics and Statistics, Nanjing University of Science and Technology,\\
Nanjing 210094, P.R. CHINA\\
$^2$School of Mathematics, Nanjing University, Nanjing 210093, P.R. CHINA}
\date{}

\begin{document}

\maketitle

\begin{abstract}
For an oriented tree $T$ of order $t\ge 2$ and a positive integer $k$, the oriented Ramsey number $r(T,k)$ is the smallest integer $N$ such that every tournament of order $N$ whose arcs are colored with $k$ colors contains a monochromatic copy of $T$.
Let $r(t,k)$ be the maximum of $r(T,k)$ over all oriented trees $T$ of order $t$.
It is known that $r(\PP_t,k)=(t-1)^k+1$, where $\PP_t$ is the directed path of order $t$.
Yuster (EJC, 2017) proved that for each fixed $t\ge 3$, $r(t,k)=r(\PP_t,k)$ for sufficiently large $k$.
Let $f(t)$ be the least positive integer $k$ for which this equality holds.
Yuster showed that $f(t)=O(t\log t)$ and asked for the exact value of $f(t)$.
In this paper, we prove that for every integer $t\ge3$,
\(
 f(t)=\min\{k\ge1:(t-1)^k\ge(t-2)^{k-1}(t-2+2k)\}.
\)
In particular, $f(t)$ is either $\lfloor\rho(t-2)\rfloor+2$ or $\lfloor\rho(t-2)\rfloor+3$, where $\rho$ is the unique positive root of $e^x=1+2x$.
Moreover, for every $k\ge f(t)$, the directed path $\PP_t$ is the unique oriented tree $T$ of order $t$ with $r(T,k)=r(t,k)$.
For $s\ge 3$, let $B_s$ be obtained from $\PP_{s-2}$ by adding two new inneighbors to its initial vertex.
We also determine the asymmetric oriented Ramsey number $r(T_1,\ldots,T_k)$ when each $T_i$ is a directed path of order at least two, a tree of the form $B_s$ or its reverse.
\vskip 2mm

\end{abstract}

\section{Introduction}

All digraphs considered in this paper are finite.
The order of a digraph is the number of its vertices.
An oriented graph is a digraph containing no pair of opposite arcs.
An oriented tree is an orientation of a tree.
A tournament is an orientation of a complete graph.
Given oriented graphs $H_1,\ldots,H_k$, each with at least one arc, the oriented Ramsey number $r(H_1,\ldots,H_k)$ is the minimum positive integer $N$ such that every $k$-coloring of the arcs of any tournament on $N$ vertices contains a copy of $H_i$ in color $i$ for some $1\le i\le k$.
It is well known that $r(H_1,\ldots,H_k)$ exists if and only if each $H_i$ is acyclic.
When $H_1=\cdots=H_k=H$, we denote this number by $r(H,k)$.

For $t\ge 2$, let $\PP_t$ denote the directed path of order $t$.
For an oriented graph $D$, let $\chi(D)$ denote the chromatic number of its underlying graph.
The following theorem plays an important role in determining the oriented Ramsey numbers of directed paths.

\begin{theorem}[Gallai \cite{Gallai}, Hasse \cite{Hasse}, Roy \cite{Roy} and Vitaver \cite{Vitaver}]\label{thm:ghrv}
Every nonempty oriented graph $D$ contains a directed path of order at least $\chi(D)$.
\end{theorem}

Using Theorem~\ref{thm:ghrv}, Chv\'atal \cite{Chvatal}, Gy\'arf\'as and Lehel \cite{GL}, and Bermond \cite{Bermond} independently obtained the upper bound in the following theorem.
Gy\'arf\'as and Lehel further showed that this bound is best possible.

\begin{theorem}[Gy\'arf\'as and Lehel \cite{GL}]\label{thm:path}
For any integers $k\ge1$ and $t_1,\ldots,t_k\ge2$,
\[
r(\PP_{t_1},\ldots,\PP_{t_k})=\prod_{i=1}^{k}(t_i-1)+1.
\]
\end{theorem}

Taking $t_1=\cdots=t_k=t$ in Theorem \ref{thm:path}, we obtain $r(\PP_t,k)=(t-1)^k+1$.

In general, different orientations of the same tree may have different oriented Ramsey numbers.
It is therefore natural to determine the best possible upper bound on $r(T,k)$ in terms of the order $t$ of $T$ and the number $k$ of colors.
For $k=1$, this problem dates back to 1971, when Sumner conjectured that every tournament on $2t-2$ vertices contains every oriented tree of order $t\ge 2$.
If true, the bound is best possible, since a regular tournament on $2t-3$ vertices contains no star of order $t$ with all arcs directed away from its center.
K\"uhn, Mycroft and Osthus \cite{KMO} proved Sumner's conjecture for sufficiently large $t$.

A multicolor version of Sumner's problem is to determine the smallest integer $N$ such that every tournament on $N$ vertices contains a monochromatic copy of each oriented tree of order $t$ in every $k$-coloring of its arcs.
In terms of oriented Ramsey numbers, this amounts to determining
\[
r(t,k)=\max\{r(T,k):T\text{ is an oriented tree of order }t\}.
\]
By Theorem~\ref{thm:path}, $r(t,k)\ge r(\PP_t,k)=(t-1)^k+1$.
For each fixed $k$, Buci\'c, Letzter and Sudakov \cite{BLS} showed that this lower bound is best possible up to a constant factor.
More precisely, they proved that $r(t,k)\le c_kt^k$ for some constant $c_k$.

For an oriented tree $T$, let $\ell(T)$ denote the length of a longest directed path in $T$.
Buci\'c, Letzter and Sudakov \cite{BLS} further proved that $r(P,k)=\Theta_k((t-1)\ell(P)^{k-1})$ when $P$ is an oriented path of order $t$, and asked whether the same estimate holds for arbitrary oriented trees.
Lu and Chen \cite{LC} answered this question in the affirmative and also obtained bounds for the asymmetric case.
Among all oriented trees of order $t$, the directed path $\PP_t$ is the only one for which $\ell(T)=t-1$.
For each fixed oriented tree $T$ of order $t$ other than $\PP_t$, we have $\ell(T)\le t-2$ and hence $(t-1)\ell(T)^{k-1}=o((t-1)^k)$ as $k\to\infty$.
This suggests that for each fixed $t$, the directed path $\PP_t$ should attain $r(t,k)$ for sufficiently large $k$.
However, the above estimate does not imply this since it provides no suitable bound on the implicit constants as $k$ increases.

In 2017, Yuster \cite{Yuster} proved that for each fixed $t\ge 3$, the directed path $\PP_t$ attains $r(t,k)$ for sufficiently large $k$.
More precisely, he proved that $r(t,k)=(t-1)^k+1$ whenever
\[
\left(1+\frac{1}{t-2}\right)^k>1+2k(t-2).
\]
His proof also shows that under this condition, $\PP_t$ is the unique oriented tree of order $t$ attaining $r(t,k)$.

Note that $r(t,1)\ge 2t-2>t=r(\PP_t,1)$ for $t\ge3$, so some restriction on $k$ is necessary.
Perhaps motivated by this observation, Yuster \cite{Yuster} asked for the exact value of
\[
f(t)=\min\{k\ge1:r(t,k)=(t-1)^k+1\}.
\]
The above sufficient condition implies that $f(t)=O(t\log t)$.
Yuster observed that $r(3,2)=6$ and $r(3,k)=2^k+1$ for $k\ge3$, so $f(3)=3$.
He also proved that $r(4,2)=13$ and that $r(S,2)=8t-19$ for the oriented star $S$ of order $t\ge4$ whose center has outdegree $\lfloor t/2\rfloor$.
For $4\le t\le6$, we have $r(t,2)\ge r(S,2)>(t-1)^2+1$ and hence $f(t)\ge3$.
As Yuster pointed out, it remained open whether $f(t)$ is bounded by an absolute constant.

In this paper, we determine the exact value of $f(t)$ for every integer $t\ge 3$, answering Yuster's question.

\begin{theorem}\label{thm:main}
For every integer $t\ge 3$,
\[
f(t)=\min\{k\ge 1:(t-1)^k\ge (t-2)^{k-1}(t-2+2k)\}.
\]
Moreover, for every $k\ge f(t)$, we have $r(t,k)=(t-1)^k+1$, and $\PP_t$ is the unique oriented tree of order $t$ attaining $r(t,k)$.
\end{theorem}

We derive the following explicit formula for $f(t)$ from Theorem~\ref{thm:main}.

\begin{corollary}\label{cor:explicit}
Let $\rho$ be the unique positive root of $e^x=1+2x$.
For each integer $t\ge3$, let $k_0=\lfloor\rho(t-2)\rfloor+2$.
Then
\[
f(t)=
\begin{cases}
\lfloor\rho(t-2)\rfloor+2,&\text{if }(t-1)^{k_0}\ge(t-2)^{k_0-1}(t-2+2k_0),\\
\lfloor\rho(t-2)\rfloor+3,&\text{otherwise}.
\end{cases}
\]
\end{corollary}

For $t\ge 3$, let $B_t$ be the oriented tree obtained from $\PP_{t-2}$ by adding two new inneighbors to its initial vertex, where $\PP_1$ consists of a single vertex.
Let $B_t^{-}$ denote the reverse of $B_t$.
Both $B_t$ and $B_t^{-}$ contain a directed path of length $t-2$, the largest possible length for an oriented tree of order $t$ other than $\PP_t$.
Our next result extends Theorem~\ref{thm:path} to include $B_t$ and $B_t^{-}$.

\begin{theorem}\label{thm:asym}
For each $1\le i\le k$, let $T_i$ be a directed path of order $t_i\ge2$ or one of $B_{t_i}$ and $B_{t_i}^{-}$ with $t_i\ge3$.
Let $I$ consist of the indices for which $T_i$ is not a directed path.
Let $s_i=t_i-2$ if $i\in I$ and $s_i=t_i-1$ otherwise.
Then
\[
r(T_1,\ldots,T_k)=1+\left(\prod_{i=1}^k s_i\right)
\left(1+2\sum_{i\in I}\frac{1}{s_i}\right).
\]
In particular, $r(B_t,k)=(t-2)^{k-1}(t-2+2k)+1$.
\end{theorem}

The proof of Theorem~\ref{thm:asym} also shows that $r(T,k)\le r(B_t,k)$ for every oriented tree $T$ of order $t$ with $\ell(T)=t-2$.
Combining Theorems~\ref{thm:path}, \ref{thm:main} and \ref{thm:asym}, we see that to determine $f(t)$, it suffices to compare the oriented Ramsey numbers of $\PP_t$ and $B_t$.
In fact, for every integer $t\ge 3$,
\[
f(t)=\min\{k\ge 1:r(\PP_t,k)\ge r(B_t,k)\}.
\]

\section{Preliminaries}\label{sec:prelim}

For a digraph $D$ and $U\subseteq V(D)$, let $D[U]$ be the subdigraph induced by $U$.
Let $e(D)$ denote the number of arcs of $D$.
We denote an arc with tail $u$ and head $v$ by $u\to v$.
An outneighbor of $u$ is a vertex $v$ with $u\to v$, and an inneighbor is a vertex $v$ with $v\to u$.
Their numbers are $d_D^+(u)$ and $d_D^-(u)$, respectively.
For $U\subseteq V(D)$, let $N_D^+(U)$ be the union of the outneighborhoods of the vertices of $U$.
For an event or a set $E$, its indicator $\ind_E$ is one on $E$ and zero elsewhere.

\subsection{Vertex orders}

Fix a linear order of the vertices of an oriented graph $D$.
An arc $u\to v$ is forward if $u<v$ and backward if $v<u$.
Unless stated otherwise, choose an order with as many forward arcs as possible.
Let $A$ be the spanning subdigraph of $D$ consisting of its forward arcs.
For each backward arc $v\to u$ there is a directed path from $u$ to $v$ in $A$.
Indeed, otherwise adding $v\to u$ to $A$ would leave an acyclic graph, and a topological order would have more forward arcs.
Thus the ends of every arc of $D$ are joined by a directed path in $A$.
Along such a path the length of a longest path in $A$ ending at a vertex strictly increases, and the length of a longest path starting there strictly decreases.
Each of these two lengths therefore defines a proper vertex coloring of $D$.
Unless otherwise specified, paths in a digraph are directed.
Here and below a path of length zero consists of a single vertex.

We shall also use labelings in which adjacent vertices may have the same label.
For a map $H\colon V(D)\to\mathbb Z$, call an arc internal if its ends have equal labels and denote the number of such arcs by $e_H(D)$.
Let $B$ count the arcs $u\to v$ of $A$ with $H(u)\ge H(v)$, and let $B_0$ count those with equality.
Order the classes by increasing label and choose any order within each class.
Let $B'$ count the internal arcs that are backward in this new order.
Then
\begin{equation}\label{eq:order}
 e_H(D)\le B+B'.
\end{equation}
Indeed, the new order retains the $e(A)-B$ forward arcs with increasing labels and has $e_H(D)-B'$ forward arcs within the classes.
Their sum is at most $e(A)$ by maximality.
If we reverse the original order within every class, the internal arcs that become backward are precisely the originally forward internal arcs.
Hence $B'=B_0$ and $e_H(D)\le B+B_0$.

\subsection{The asymmetric Ramsey number}

Assign integer heights to the vertices of an oriented tree $T$ of order $t\ge2$ so that each arc increases the height by one and the minimum height is zero.
Starting at any vertex, follow the unique paths in the underlying tree, adding one along an arc and subtracting one against it.
This determines all heights up to an additive constant, fixed by the minimum.
Let $s$ be the maximum height, $m=t-1$ and $g=m-s$.
Every directed path increases the height by its length, so $\ell(T)\le s$.
An underlying path from height zero to height $s$ traversing $j$ arcs backwards has length $s+2j\le m$.
Thus for $g\le1$ this path is directed.
It follows that $g=0$ exactly for directed paths, and $g=1$ exactly when $\ell(T)=t-2$, in which case the remaining edge joins a leaf to the path.

\begin{lemma}\label{lem:one}
Suppose $g=1$ and $D$ is an oriented graph containing no copy of $T$.
Then $V(D)$ has a partition into $s-1$ independent sets and a set $X$ such that $e(D[Y])\le |Y|$ for every $Y\subseteq X$.
Empty parts are allowed.
\end{lemma}

\begin{proof}
Reversing both $T$ and $D$ if necessary, assume that the extra arc goes from the vertex at height $a$ on the directed path to the leaf.
Then $b=s-a\ge1$.
Let $U$ consist of the vertices starting a path of length $b-1$ in $A$, and put $X=\{v\in U:d^+_{A[U]}(v)\le1\}$.
Among the orders maximizing $e(A)$, first minimize $|U|$ and then $|X|$.
Every predecessor in $A$ of a vertex in $U$ lies in $U$.
Thus putting $U$ first preserves every forward arc and by maximality leaves $A$ unchanged.

No path of length $a$ in $A$ ends at a vertex $v\in U\setminus X$.
Otherwise choose two forward outneighbors of $v$ in $U$.
Use the earlier as the leaf and continue from the later for $b-1$ steps.
Since the continuation avoids the leaf and the path ending at $v$, this gives a copy of $T$.
Color $U\setminus X$ by longest forward path lengths ending there and $V(D)\setminus U$ by longest forward path lengths starting there.
By the preceding subsection these give at most $a$ and $b-1$ independent sets, respectively, hence at most $s-1$ in total.

It remains to bound the arcs inside $X$, including the backward arcs.
Fix $v\in X$.
Among the optimal orders with these same sets $U,X$ and with $U$ first, choose one maximizing the number of forward arcs from $v$ into $X$.
If $v\to u$ is backward with $u\in X$, move $u$ to the end of $U$.
Since $u\in X$ we lose at most one forward arc and gain at least $v\to u$, hence by maximality we lose and gain exactly one arc each.
The order outside $U$ is unchanged and no forward path from outside can enter $U$, since $U$ still comes first.
The new set of vertices starting forward paths of length $b-1$ is therefore contained in $U$ and equals $U$ by minimality.
Within $U$ only $u$ and $v$ change forward outdegree, with $u$ dropping to zero and $v$ gaining one.
Thus $X$ cannot grow and by minimality is unchanged.
But $v$ now has one more forward arc into $X$, a contradiction.
Hence $d^+_{D[X]}(v)\le1$ for every $v\in X$, which gives the desired bound by summing over $Y$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:asym}]
Consider a coloring avoiding $T_i$ in color $i$ for every $i$, and let $D_i$ be the spanning subdigraph of color $i$.
Partition its vertices into classes indexed by $0,\ldots,s_i-1$, allowing empty classes.
For $i\notin I$ take independent classes by Theorem~\ref{thm:ghrv}.
For $i\in I$ use Lemma~\ref{lem:one}, giving index zero to $X_i$, since both $B_{t_i}$ and its reverse have longest path length $t_i-2$.

Group vertices by their vectors $z$ of class indices and set $I_z=\{i\in I:z_i=0\}$.
Within each group $V_z$ only colors in $I_z$ occur, each on at most $|V_z|$ arcs.
Hence $\binom{|V_z|}{2}\le |I_z|\,|V_z|$, giving
\[
 \sum_z|V_z|\le\sum_z(1+2|I_z|)
 =\prod_{i=1}^k s_i+2\sum_{i\in I}\prod_{j\ne i}s_j,
\]
since $z_i=0$ for $\prod_{j\ne i}s_j$ vectors.
This proves the upper bound and, as only $g=1$ was needed for the trees indexed by $I$, also gives
\begin{equation}\label{eq:one}
 r(T,k)\le s^{k-1}(s+2k)+1\quad\text{if }g=1.
\end{equation}

To attain the bound on the tournament order, take disjoint groups of sizes $1+2|I_z|$.
Between two groups use the first coordinate in which their vectors differ as the color and orient all arcs towards the larger coordinate.
For $I_z=\{i_1,\ldots,i_d\}$ identify $V_z$ with the residues modulo $2d+1$ and color $p\to p+j$ by $i_j$ for $1\le j\le d$.
This covers each pair once since the nonzero residues are precisely $\pm1,\ldots,\pm d$.

For $i\notin I$ the $i$th coordinate increases along every arc of color $i$, excluding $\PP_{t_i}$.
For $i\in I$ we first exclude $B_{t_i}$ in color $i$.
Each vertex with $z_i=0$ receives one arc of color $i$ within its group and none from outside.
From $z_i>0$ a path of that color strictly increases the coordinate and has length at most $s_i-2$.
Thus no vertex has two inneighbors and starts a path of length $s_i-1$ in color $i$, excluding $B_{t_i}$ even when $s_i=1$.
Now reverse all arcs of color $i$ whenever $T_i=B_{t_i}^{-}$.
A copy of $B_{t_i}^{-}$ in that color would have been a copy of $B_{t_i}$ before reversal.
Thus the tournament of the claimed order minus one avoids every prescribed copy.
Taking all $T_i=B_t$ gives equality in \eqref{eq:one}, so $r(T,k)\le r(B_t,k)$ whenever $\ell(T)=t-2$.
\end{proof}

\subsection{A counting lemma}\label{sec:counting}

We first determine the range of $k$ for which $r(\PP_t,k)\ge r(B_t,k)$.
For the rest of the paper suppose $t\ge3$.
For this comparison, let $b=t-2=m-1$.
Strict convexity and the signs at $0,1,2$ show that $e^x-1-2x$ has a unique positive root $\rho\in(1,2)$.
For $x>0$, the inequality $(b+1)^x\ge b^{x-1}(b+2x)$ is equivalent to
\[
 \int_0^1(1+z/b)^{x-1}\,dz
 =\frac b x\big((1+1/b)^x-1\big)\ge 2=\int_0^1e^{\rho z}\,dz.
\]
The first integral is continuous and strictly increasing in $x$.
For $b,z>0$, comparison of derivatives with respect to $z$ and equality at zero yield
\[
 \frac{2z}{2b+z}<\log(1+z/b)<\frac zb.
\]
Thus for $0<z\le1$ the first integrand is below $e^{\rho z}$ at $x=\rho b+1$ and above it at $x=\rho b+2$, since $\rho z<2$.
Consequently the unique positive root $x_b$ of $(1+1/b)^x=1+2x/b$ satisfies
\begin{equation}\label{eq:rho}
 \rho b+1<x_b<\rho b+2.
\end{equation}
Let $K(t)=\lceil x_b\rceil$.
By monotonicity, for positive integers $k$ we have $m^k\ge b^{k-1}(b+2k)$ exactly when $k\ge K(t)$.
The two sides have opposite parity, so Theorems~\ref{thm:path} and~\ref{thm:asym} give
\begin{equation}\label{eq:compare}
\begin{aligned}
 r(B_t,k)&>r(\PP_t,k) &&\text{if }1\le k<K(t),\\
 r(B_t,k)&<r(\PP_t,k) &&\text{if }k\ge K(t).
\end{aligned}
\end{equation}
Thus $f(t)\ge K(t)$, and for $k\ge K(t)$ it remains by \eqref{eq:one} to prove $r(T,k)\le m^k$ for $g\ge2$.

Put $\gamma=1.256$ and $E_g=e^{\gamma g}$.
Summing the exponential series through degree eight and bounding the remainder by $\gamma^9/(9!(1-\gamma/10))$ gives $3.5113<e^\gamma<3.5114<1+2\gamma$, so $\gamma<\rho$.
For a labeling $H$ of an oriented graph $D$ of order $N>0$ with labels in $\mathcal L=\{0,\ldots,s-1\}$, write $d_\ell=s|H^{-1}(\ell)|/N$.
We now allow internal arcs in all classes and use the variation in class sizes to estimate their number.

\begin{lemma}\label{lem:count}
Let $T$ be an oriented tree of order $t$ with $g\ge2$, and let $k\ge K(t)$.
If every oriented graph $D$ of order $N>0$ containing no copy of $T$ admits a labeling $H$ with
\begin{equation}\label{eq:test}
 \frac{s}{N}e_H(D)-\frac{E_g}{2}\sum_{\ell\in\mathcal L}(d_\ell-1)^2<\frac{E_g-1}{2\gamma},
\end{equation}
then $r(T,k)\le m^k$.
\end{lemma}

\begin{proof}
Suppose a tournament of order $N\ge m^k$ has a coloring with no monochromatic $T$.
Put $a=N/s^k\ge(1+g/s)^k$.
By \eqref{eq:rho}, $k-1>\gamma(m-1)$, and for $0<z\le g$ we have $2s+z\le 2(m-1)$.
The logarithmic bound above gives $(1+z/s)^{k-1}>e^{\gamma z}$.
Taking $z=g$ gives $a>E_g$, and integrating gives
\[
 \frac{s(a-1)}{k}\ge\int_0^g(1+z/s)^{k-1}\,dz
 \ge\frac{E_g-1}{\gamma}.
\]

Choose a labeling $H_i$ as in \eqref{eq:test} for each color graph $D_i$, with class ratios $d_{i,\ell}$.
For each $\tau\in\mathcal L^k$ let $n_\tau$ count the vertices with label vector $\tau$.
Let $\mathbb E$ denote the arithmetic mean over all $s^k$ vectors, including those with $n_\tau=0$.
For each vector let $Z=n_\tau/a-1$ and $Z_i=d_{i,\tau_i}-1$.
Since $a$ is the mean of $n_\tau$, we have $\mathbb E Z=0$.
The mean of $Z$ over the $s^{k-1}$ vectors with $\tau_i$ fixed is
\[
 \frac{|H_i^{-1}(\tau_i)|}{a s^{k-1}}-1=Z_i.
\]
Multiplying by $Z_i$ before averaging gives $\mathbb E[ZZ_i]=\mathbb E Z_i^2$.
Also $\mathbb E[Z_iZ_j]=0$ for $i\ne j$, since each factor has mean zero and the two coordinates vary independently.
Expanding $\mathbb E[(Z-\sum_i Z_i)^2]\ge0$ therefore gives
\[
 \mathbb E Z^2\ge\sum_i\mathbb E Z_i^2
 =\frac1s\sum_{i,\ell}(d_{i,\ell}-1)^2.
\]
Every pair with equal vectors contributes an internal arc in its color, so
\[
 2\sum_i e_{H_i}(D_i)\ge\sum_\tau n_\tau(n_\tau-1)
 =N(a-1+a\mathbb E Z^2).
\]
Multiplying by $s/(2N)$ and using $a>E_g$ shows that the sum of the left sides of \eqref{eq:test} is at least $s(a-1)/2\ge k(E_g-1)/(2\gamma)$, a contradiction.
\end{proof}

Let $\av$ denote a weighted average over a finite or countable list of labelings, with repetitions allowed and positive coefficients of sum one.
For each labeling choose real weights $W(\ell)$ such that
\begin{equation}\label{eq:cost}
 \av e_H(D)\le\av\sum_v W(H(v)),\quad
 \sum_\ell\av W(\ell)\le\alpha
 \quad\text{and}\quad \sum_\ell\av W(\ell)^2\le\beta^2.
\end{equation}
The last sum averages the squares and ensures absolute convergence even for signed weights.
Since $(s/N)\sum_v W(H(v))=\sum_\ell W(\ell)d_\ell$, completing the square in each $d_\ell-1$ bounds the average left side of \eqref{eq:test} by
\[
 \Psi:=\sum_\ell\av\left(W(\ell)+\frac{W(\ell)^2}{2E_g}\right)
 \le\alpha+\frac{\beta^2}{2E_g}.
\]
Thus $\Psi<(E_g-1)/(2\gamma)$ guarantees a labeling satisfying \eqref{eq:test}.

To prove the first inequality of \eqref{eq:cost} using \eqref{eq:order}, charge one unit to an end of each arc for each occurrence in $B$ or $B'$.
It suffices to cover the average charge at each vertex $v$ by $\av W(H(v))$.
We can transfer a charge at index $i$ to index $j$ if the vertex charged must have a label in a set $S$ at $j$.
For averaging coefficients $p_i,p_j$, add $p_i/p_j$ to each weight in $S$ at $j$, contributing $p_i$ on average at that vertex.
Contributions from different transfers are added.

\section{Two lemmas on oriented trees}\label{sec:layers}

Throughout this section $A$ is an oriented graph with a linear order in which every arc is forward.
By specifying which vertices of a subtree come first and last, we can join successive embeddings at a single vertex.

\subsection{Embedding with prescribed ends}

\begin{lemma}\label{lem:piece}
Let $T'$ be an oriented tree of order $n$ and maximum height $h\ge1$, and let $x,y$ be specified vertices at heights $0,h$, respectively.
For $S,R\subseteq V(A)$ form layers $0,\ldots,h$ with copies of $S,R$ in the first and last layers and copies of $V(A)$ in all other layers.
Include $(u,i)\to(v,i+1)$ whenever both copies are present and $u\to v$ is an arc of $A$.
Order each layer by the projections $(u,i)\mapsto u$.

Suppose $A$ has no copy of $T'$ in which the image of $x$ is first and belongs to $S$ and that of $y$ is last and belongs to $R$.
Then we can delete arcs to destroy all paths from layer $0$ to layer $h$, assigning each deletion to one end of the arc.
For each pair of consecutive layers there are two nonnegative integer bounds, one on the number of deletions assigned to any single tail and one on the number assigned to any single head.
The sum of these $2h$ bounds is at most $\binom{n-1}{2}$.
\end{lemma}

\begin{proof}
Root $T'$ at $x$ and list the vertices of the underlying path $P$ from $x$ to $y$ first, in order.
List all other vertices with parents before children, obtaining $v_1=x,\ldots,v_n$.
For $a\ge2$ let $q_a$ count the pairs $\{v_i,v_a\}$ with $i<a$ and $v_i$ not the parent of $v_a$.
Omit a pair if its heights differ and it contains $x$ or $y$.
The order of the images will rule out coincidences for these pairs.

Call a path through all layers a full path.
Its projections strictly increase.
Starting with the layered graph $G_n$, form $G_{a-1}$ from $G_a$ for $a=n,\ldots,2$ as follows.
At each vertex in the layer of the parent of $v_a$, list all arcs joining it to the layer of $v_a$ that lie on full paths in $G_a$.
Rank each arc by the best endpoint attainable on a full path through it, using the following preferences.
For a step down in height prefer a later start.
For a step up prefer a later finish if $v_a\in P$ and an earlier finish otherwise.
After making all lists, delete the best $q_a$ arcs from each, or all if fewer, breaking ties arbitrarily.
Assign them to the vertex at which they were listed.
This adds $q_a$ to just one bound, so their sum is $\sum_a q_a\le\sum_{a=2}^n(a-2)=\binom{n-1}{2}$.

Suppose a full path survives in $G_1$.
Map $x$ to the projection of its start.
Embed the vertices in order, keeping for each $v_i$ a full path in $G_i$ whose projection at the height of $v_i$ is its image.
These paths may intersect, but the images must be distinct.
At step $a$ the parent's path lies in $G_{a-1}$, since the graphs are nested.
Its arc between the two relevant layers survived the deletion from its list.
Together with the $q_a$ deleted arcs it gives $q_a+1$ candidates for the image of $v_a$, all adjacent to the parent in the required direction.
Their projections are distinct since they lie in one layer.
For a step up, keep the parent's path up to the parent and continue through the chosen arc to its best attainable finish in $G_a$.
For a step down, keep the path from the parent onwards and prepend a path through the chosen arc from its latest possible start.
These two parts meet only at the parent because they use disjoint layers elsewhere.
For a deleted arc the chosen endpoint is at least as good as on the parent's path by the ranking, and the surviving arc itself allows the old endpoint.

Thus every candidate path starts at or after the image of $x$.
Along $P$ the finishes never move earlier, so every candidate for $y$ follows all earlier images of height below $h$.
Once $y$ is embedded, all paths used so far finish at or before its image.
Off $P$ both ends of a candidate path lie between those of its parent's path.
Consequently no candidate of positive height can coincide with $x$, and no candidate of height below $h$ can coincide with an already embedded $y$.
This excludes all omitted pairs, so at most $q_a$ candidates are forbidden.
Choosing an unused image at each step gives the required copy with $x$ first and $y$ last, a contradiction.
\end{proof}

\subsection{The levels of an oriented tree}

For $T$ as in Section~\ref{sec:prelim}, call the pair of heights $j,j+1$ position $j$ and let $c_j$ count its arcs.
An underlying path between the extreme heights meets every position, so
\[
 c_j\ge1\quad \text{and} \quad \sum_{j=0}^{s-1}(c_j-1)=g.
\]
Suppose $g\ge1$ and put $J=\{j:c_j\ge2\}$ and $d=|J|$, so $1\le d\le g$.
For an interval $I$ of consecutive positions in $J$ let $b_I=\sum_{j\in I}(c_j-1)$ count the additional arcs there.
Define
\[
 M(1)=1\quad\text{and}\quad M(b)=2b^2-7b+9\quad(b\ge2).
\]

\begin{lemma}\label{lem:bits}
Specify one vertex of $T$ at height $0$ and one at height $s$.
Suppose that $A$ contains no copy of $T$ in which their images come first and last, respectively.
Then there are subsets $U_0,\ldots,U_s$ of $V(A)$ with $U_0=V(A)$ and $U_s=\varnothing$ having the following properties.
Call an arc $u\to v$ exceptional at position $j$ if
\begin{equation}\label{eq:bad}
 u\in U_j\quad \text{and} \quad v\notin U_{j+1}.
\end{equation}
An arc can be exceptional only at a position in $J$.
At each $j\in J$ we can assign every arc exceptional at $j$ to one end, with at most $m_{j,+}$ arcs assigned to each tail and $m_{j,-}$ to each head.
The assignments are made separately at each position, even if the same arc is exceptional at several positions.
We can choose nonnegative integer bounds such that, for every maximal interval $I$ of consecutive positions in $J$,
\[
 1\le C_I:=\sum_{j\in I}(m_{j,+}+m_{j,-})\le M(b_I).
\]
If $|I|=b_I$, we can take one bound equal to one and the other equal to zero at each position of $I$.
\end{lemma}

\begin{proof}
At each position $j$ outside $J$ the unique arc separates the vertices of height at most $j$ from those of height at least $j+1$.
Indeed, its removal leaves exactly two components and no edge across the cut.
Taking each such arc as a separate piece leaves one nontrivial component for each maximal interval $I$ in $J$, with $\ell+b$ arcs where $\ell=|I|$ and $b=b_I$.
Specify the vertices incident with the preceding and following pieces as the first and last vertices of each component, using the prescribed vertices at the two extremes of $T$.
Consecutive removed arcs likewise meet at the unique vertex of their common height.

When $\ell=b$ exactly two arcs cross each position of $I$.
The underlying path between the specified vertices crosses each position an odd number of times, hence once.
Call this directed path the main path.
At every vertex off the main path there is at most one incoming and one outgoing arc, since the main path already uses one arc at each position.
Thus each branch, including its attaching arc, is a directed path to or from the main path.
These additional paths occupy disjoint intervals partitioning $I$, as each position has one additional arc.
Pair each with the corresponding segment of the main path to form a piece consisting of two paths of equal length with a common initial or terminal vertex.
Specify the ends of the main segment in each such piece.
For $\ell<b$ keep the whole component as one piece.

Starting with $U_0=V(A)$, process the pieces in increasing order of height.
For a piece spanning heights $p,\ldots,q$, let $U_q$ consist of the last images of its copies in $A$ with the specified vertices first and last and the first image in $U_p$.
Inductively each vertex in $U_p$ is the last image of a copy of the preceding pieces, with just the initial vertex for $p=0$.
We can join the new copy there since all its other images follow the common vertex.
Hence $U_s=\varnothing$.
For a single removed arc $U_{p+1}=N_A^+(U_p)$, giving no exceptional arc.

For each other piece form the layers of Lemma~\ref{lem:piece} with $S=U_p$ and $R=V(A)\setminus U_q$, shifting heights by $-p$.
By definition of $U_q$ no copy has the required ends.
After deleting arcs to destroy all full paths as described below, take $U_i$ for $p<i<q$ to be the projections reachable from the first layer in layer $i-p$.
Every exceptional arc must then have been deleted at its position.
Indeed its tail is reachable and its head is present in the next layer, even at the last step since the head then belongs to $R$.
A surviving arc would make its head reachable, contradicting either \eqref{eq:bad} or the absence of full paths.

When $\ell<b$ use Lemma~\ref{lem:piece}, taking $C_I=\sum_a q_a$ from its proof.
This is positive since some two of the $1+\ell+b$ vertices have equal height and such a pair is counted.
For $\ell=1$ we have $C_I\le\binom{b+1}{2}\le M(b)$ since the difference is $3(b-2)(b-3)/2$.
For $\ell\ge2$ write $x,y$ for the specified ends and use local heights $0,\ldots,\ell$ with $n_i$ vertices at height $i$.
Among the $\ell+b-1$ vertices other than $x,y$, all $\ell+b-\deg x-\deg y$ edges are excluded from the count.
Pairs involving $x$ or $y$ contribute only $n_0+n_\ell-2$.
Each vertex at either extreme has a neighbor in the adjacent layer, so $n_0-1+\deg x\le c_0$ and $n_\ell-1+\deg y\le c_{\ell-1}$ in local numbering.
Using $\sum_j c_j=\ell+b$ we obtain
\[
 C_I\le\binom{\ell+b-1}{2}-\sum_{j=1}^{\ell-2}c_j
 \le\binom{\ell+b-1}{2}-2(\ell-2)\le M(b).
\]
The last expression before $M(b)$ increases by $\ell+b-3$ when $\ell$ increases by one and equals $M(b)$ at $\ell=b-1$.

For a piece of two paths suppose first that they have a common initial vertex.
Mark the last layer and work backwards, marking a vertex if it has at least two marked outneighbors in the next layer.
If a vertex of the first layer were marked, we could start two paths there with distinct marked outneighbors.
Until one path is complete, extend the earlier of the two current ends to a marked outneighbor avoiding the projection of the other end.
This is possible since marked outneighbors in the same layer have distinct projections.
Both current ends then still follow all previously used projections except themselves, since the end just extended preceded both.
Once a path is complete, extend the other while avoiding the completed end, the only used projection that could still be encountered.
Thus the projected paths meet only at their start, and taking the path finishing later as the main segment gives a forbidden copy since both finishes belong to $R$.

Hence the first layer is unmarked.
Delete arcs from unmarked to marked vertices, destroying all full paths at a cost of at most one deletion per tail at each position.
For a common terminal vertex reverse the arcs, the layers and the vertex order, interchanging $S,R$, to get the same bound per head.
These pieces give $C_I=\ell=b\le M(b)$ as required.
\end{proof}

Let $C=\sum_I C_I$, where the sum runs over the maximal intervals.
The successive differences of $M$ are nondecreasing, since $M(2)-M(1)=2$ and $M(b+1)-M(b)=4b-5$ for $b\ge2$.

\section{\texorpdfstring{The case $g\ge4$}{The case g >= 4}}\label{sec:large}

Let $\kappa$ be the number of maximal intervals of consecutive positions in $J$.
When $\kappa\ge2$, we call the first and last of these intervals the outer intervals and the others the inner intervals.

\begin{proposition}\label{prop:large}
Let $T$ be an oriented tree of order $t$ and let $k\ge K(t)$.
If $g\ge4$, or $g=3$ and $\kappa\le2$, then $r(T,k)\le(t-1)^k$.
\end{proposition}

\noindent\textbf{Proof.}\enspace%
By Lemma~\ref{lem:count}, it suffices to verify \eqref{eq:cost} with $\Psi<(E_g-1)/(2\gamma)$.
We use Lemma~\ref{lem:bits} to locate the arcs counted by $B$ and $B_0$.
A single choice of labels may place the ends of these arcs far from the corresponding positions in $J$.
We vary the labels so that each such arc can be counted close to one of these positions.

\subsection{Vertex labels}\label{sec:labels}

Let $D$ be an oriented graph of positive order containing no copy of $T$, and let $A$ be the graph of forward arcs in an order with as many forward arcs as possible.
Let $s_{\mathrm L}=\min J$ and $s_{\mathrm R}=s-1-\max J$.
Let $P$ consist of the vertices at which no forward path of length $s_{\mathrm L}$ ends.
Of the remaining vertices let $Q$ consist of those starting no forward path of length $s_{\mathrm R}$, and let $V'=V(D)\setminus(P\cup Q)$.
No forward arc enters $P$ from outside or leaves $Q$ for $V'$.
Indeed, a forward arc entering $P$ from outside would extend a path of length $s_{\mathrm L}$, and a forward arc from $Q$ to $V'$ could be followed by a path of length $s_{\mathrm R}$.
Thus arranging the parts as $P,V',Q$ preserves every forward arc and, by maximality, leaves $A$ unchanged.
The order within $V'$ is also optimal, since any improvement there would improve the whole order.

The unique arcs at the first $s_{\mathrm L}$ and last $s_{\mathrm R}$ positions form two directed paths by the decomposition in Lemma~\ref{lem:bits}.
Remove them, retaining their attachment vertices as the prescribed ends of the remaining tree.
For a path of length zero choose any vertex at the corresponding extreme height.
Renumber the heights from $0$ to $h=s-s_{\mathrm L}-s_{\mathrm R}$ and translate $J$ accordingly, so $0,h-1\in J$.
Let $F=A[V']$.
Any embedding in $F$ with the prescribed ends first and last would extend to $T$, since the two paths can be attached strictly before and after the copy by the definition of $V'$.
Thus Lemma~\ref{lem:bits} supplies the sets $U_0,\ldots,U_h$ on $V'$.
For $j\in J$, index the exceptional arcs assigned to each tail at $j$ by distinct integers from $1$ to $m_{j,+}$, and do the same at each head with $m_{j,-}$.
We call each possible index at a given position and in a given direction a unit.
Thus there are $C$ units, and any one unit accounts for at most one arc at each vertex in the indicated direction.

Use labels $0,\ldots,h-1$ on $V'$.
By Section~\ref{sec:prelim}, the lengths of longest forward paths ending at vertices of $P$ and starting at vertices of $Q$ partition these parts into $s_{\mathrm L}$ and $s_{\mathrm R}$ independent classes, respectively, allowing empty classes.
Use separate labels of weight zero before and after the middle labels, in increasing order of length on $P$ and decreasing order on $Q$.
We now have $s$ labels.
For Lemma~\ref{lem:count} we increase every label by $s_{\mathrm L}$ to obtain the labels $0,\ldots,s-1$.
This translation does not change the class sizes or the number of internal arcs.
Since $e_H(D)=e_H(D[V'])$, we use \eqref{eq:order} on $D[V']$ with $B'=B_0$ unless stated otherwise.
Thus we count each arc contributing to $B$ once and those contributing to $B_0$ once more.

For $v\in V'$ let $a_i(v)=\ind_{\{v\in U_i\}}$.
The sequence starts with $1$ and ends with $0$.
For each choice of thresholds $1>\theta_0\ge\cdots\ge\theta_h>0$, let
\[
 \Phi_{-1}(v)=0\quad \text{and} \quad \Phi_i(v)=\sum_{j=0}^i(a_j(v)-\theta_j).
\]
Choose $H(v)$ to be the largest index at which $\Phi_i(v)$ attains its maximum.
The first increment is positive and the last is negative, so $0\le H(v)<h$.
For each forward arc $u\to v$ with $y=H(u)\ge H(v)=x$, compare the maximum at each end with the partial sum just beyond the interval $[x,y]$.
Let
\[
 L=\Phi_y(u)-\Phi_{x-1}(u)\quad\text{and}\quad R=\Phi_x(v)-\Phi_{y+1}(v).
\]
Let $n_+$ and $n_-$ count the positions in $[x,y]$ at which this arc is exceptional and assigned to its tail and head, respectively.
We have $L\ge0$ and $R>0$ by the choice of the largest maximizing index.
A positive term $a_i(u)-a_{i+1}(v)$ occurs exactly at an exceptional position.
Summing over the interval gives
\begin{equation}\label{eq:gaps}
 \begin{aligned}
 0<L+R&=\sum_{i=x}^y\big(a_i(u)-a_{i+1}(v)\big)-(\theta_x-\theta_{y+1})\\
 &\le n_++n_--(\theta_x-\theta_{y+1}).
 \end{aligned}
\end{equation}
If $x=y$, the arc must be exceptional at $x$.
To count $B_0$, add weight one at label $j$ for each unit at position $j$.
For $B$, choose the tail if $L<n_+$ and the head otherwise.
In the latter case $0<R\le n_-$ by \eqref{eq:gaps}.
Call a position in $[x,y]$ available if the arc is exceptional there and assigned to the chosen end.
There is always an available position, since $L\ge0$ and $R>0$.

We will often count heads by reversing the arcs and the vertex order and replacing $a_b,\theta_b$ by $1-a_{h-b},1-\theta_{h-b}$.
Position $j$ becomes $h-1-j$ and the two assignments are interchanged.
The reversed sum at $\ell$ is $\Phi_{h-1-\ell}-\Phi_h$.
Thus the last maximum at $x$ becomes the first at $h-1-x$, with difference $R$ from the sum at $h-2-y$.

Since $E_g>3.5113^g$, the right side of \eqref{eq:test} exceeds $4.510,16.83,60,212,745$ for $g=2,3,4,5,6$, respectively.

\smallskip
\noindent\textbf{Case 1.} $\kappa=1$.
Take all thresholds equal to $1/2$.
Here $h=d$.
For each arc counted by $B$ choose any exceptional position in $[x,y]$.
Its assigned end has one of the $d$ labels, so each unit needs weight one at all $d$ labels for $B$ and one more at its own position for $B_0$.
The total weight is $C(d+1)$ and no label has weight above $2C$, so $\Psi\le C(d+1)(1+C/E_g)$.
If $g\ge4$ and $d<g$, then $C(d+1)\le gM(g)$ since $C\le M(g)$.
If $g\ge4$ and $d=g$, then $C=g$ by Lemma~\ref{lem:bits} and the same bound follows from $g+1\le M(g)$.
In particular $\Psi<57$ for $g=4$.

For $g=3$ we have $C\le6$, with $C=3$ if $d=3$.
For $d=1,3$ the total weight is at most $12$, and hence its sum of squares is at most $144$.
For $d=2$ the label is $a_1$, so every forward arc from class $1$ to class $0$ is exceptional at both positions, as $a_0=1$ and $a_2=0$.
Assign all such arcs at the position with the smaller bound $c=\min_j(m_{j,+}+m_{j,-})$ and each internal forward arc at its own position.
Weight $2c$ suffices at the chosen label, since the two kinds of arcs share the bound $c$ there and each arc counts at most twice.
At the other label, weight $2(C-c)$ covers internal forward arcs and weight $c$ covers arcs from class $1$ to class $0$.
Thus $\alpha\le2C+c\le15$ and $\beta^2\le(2c)^2+(2C-c)^2\le4C^2\le144$, as $c\le C/2$.
Consequently $\Psi\le15+144/(2E_3)<16.7$.

\smallskip
\noindent\textbf{Case 2.} $\kappa=2$.
The two intervals may be far apart.
We will increase a constant threshold to bring a tail label close to the first interval and decrease it to bring a head label close to the last.

For $n\in\mathbb Z$ take the constant threshold $z_n=r_n/(1+r_n)$, where $r_n=2^{n+1/2}$.
Use coefficients $p_n=p_{-n-1}=(2/5)5^{-n}$ for $n\ge0$.
The maximizing index $H_n$ is unique since $z_n$ is irrational.
For each arc choose the largest available position for a tail and the smallest for a head.
Since $R$ is irrational, $R<n_-$ whenever a head is chosen.
As $z_{-n-1}=1-z_n$ and $p_{-n-1}=p_n$, reversal reduces the last interval to the first.

Suppose the chosen position is $j$ in the first interval, and let $e=j+1$.
A head has label $x\le j$, so weight one on the first $e$ labels suffices.
For a tail $u$, all positions assigned to it in $[x,y]$ lie in $[x,j]$.
Subtracting the sum from $x$ to $j$ from $L<n_+\le\sum_{i=x}^j a_i(u)$ gives $\Phi_y(u)-\Phi_j(u)<ez_n$.
Increase $n$ by one.
If $\ell=H_{n+1}(u)>j$, let $a,b$ count the ones and zeros from $j+1$ to $\ell$.
The new sum at $\ell$ exceeds that at $j$, whereas the old difference is at most $\Phi_y(u)-\Phi_j(u)$.
Thus $a-(a+b)z_{n+1}>0$ and $a-(a+b)z_n<ez_n$, or
\[
 2br_n<a<(b+e)r_n.
\]
Hence $b\le e-1$ and $\ell+1=e+a+b<(2e-1)(1+r_n)$.
The last inequality also holds when $\ell\le j$.
Transfer the charge to the first $\lfloor(2e-1)(1+r_n)\rfloor$ labels at $n+1$ with weight $p_n/p_{n+1}$, ignoring labels outside the range.

By geometric summation,
\[
 \av r_n=\frac{.4\sqrt2}{1-.4}+\frac{.4/\sqrt2}{1-.1}<1.258
 \quad\text{and}\quad
 \av\lfloor r_n\rfloor\le .4+.16+\frac{.4\sqrt2(.4)^2}{1-.4}<.711.
\]
The ratio in the transfer cancels on averaging, since $p_{n+1}(p_n/p_{n+1})=p_n$.
Including the unit for $B_0$, we need at most
\[
 1+\lfloor(2e-1)(1+r_n)\rfloor\le(2e-1)(2+\lfloor r_n\rfloor)
\]
per unit before averaging, and hence at most $2.711(2e-1)$ on average.
At index $n$ the transfers from the two ends have ratios $p_{n-1}/p_n$ and $p_{n+1}/p_n$.
Neither exceeds five, and the smaller is at most one.
A unit used without transfer has weight at most one for $B$.
Since each interval has at least one unit, at least one unit has weight at most one for $B$ at any given index.
Including $B_0$, the weight at any label is at most $5(C-1)+1+C=6C-4$.

Let $b$ be the number of additional arcs in one interval.
By reversal, $e=j+1$ in the first interval and $e=h-j$ in the last.
If the interval has length $b$, the sum of $2e-1$ over its units is $1+3+\cdots+(2b-1)=b^2$.
If it is shorter, this sum is at most $(2b-3)M(b)$.

For $g=3$ the intervals have one and two additional arcs.
Thus $C\le4$ and the sum over both intervals is at most $1+4=5$, giving $\Psi\le2.711\cdot5(1+20/(2E_3))<16.7$.
For $g\ge4$ the nondecreasing differences of $M$ give $C\le1+M(g-1)$.
If one interval has only one additional arc, the sum over both is at most $1+(2g-5)M(g-1)$ since $b^2\le(2b-3)M(b)$ for $b\ge3$.
If both have at least two, then $C\le M(2)+M(g-2)\le M(g-1)$ and $e\le g-2$, which gives the same bound.
Using $W^2\le(6C-4)W$, we obtain
\[
 \Psi\le 2.711\big(1+(2g-5)M(g-1)\big)
 \left(1+\frac{6M(g-1)+2}{2E_g}\right).
\]
For $g=4$ this is less than $59$.
For $g\ge5$ we compare both cases with \eqref{eq:test} at the end of this section.

\subsection{The inner intervals}\label{sec:pulse}

Suppose $\kappa\ge3$.
An inner position $j$ can be far from either end.
To count charges far from $j$, we vary one parameter so that the vertex classes of a fixed label form a decreasing sequence of sets.
A vertex charged in one set cannot occur in the next.
We can thus count a charge by the difference of two indicators.
Taking the same difference at every step of a long list would leave only its two end terms.
We use unequal multiplicities to keep both the mean weight and the mean square small.
\begin{lemma}\label{lem:pulse}
Fix a position $j$ and numbers $\nu>0$ and $0<\lambda\le1$ with $\xi=\nu/\lambda\ge1$.
There is a finite list of nonincreasing sequences $(T_i)_{i=0}^h$ with entries in $[0,1)$ and the following property.
For each sequence use $\theta_i=\theta_i^*+\lambda T_i$, where $(\theta_i^*)$ is fixed and the resulting thresholds satisfy the conditions in Section~\ref{sec:labels} for every sequence.
Suppose each vertex $u$ receives at most one charge per labeling, and can receive it only if for some $0\le x\le j$,
\[
 j\le H(u)\quad\text{and}\quad \Phi_{H(u)}(u)-\Phi_{x-1}(u)<\nu.
\]
Use the last maximizing index throughout the list, or the first throughout.
In the latter case we may replace $<\nu$ by $\le\nu$.
There are weights $W(\ell)\le1$ such that at each vertex $u$ the average of $W(H(u))$ is at least its average charge.
Moreover, $0\le\av W(\ell)\le1$ for each label and
\begin{equation}\label{eq:pulse}
 \sum_\ell\av\big(W(\ell)+cW(\ell)^2\big)\le(2.8+225c)\xi
 \quad (0\le c\le1/10).
\end{equation}
Here $\av$ is the arithmetic mean over the list.
The weights can be chosen independently of the fixed sequence $(\theta_i^*)$ and of the arcs assigned to the vertices.
\end{lemma}

\begin{proof}
We construct the sequences so that for each $\ell\ge j$, changing one parameter preserves the maximum at $\ell$ and increases its advantage over each sum before $j$ by at least $\nu$.
The parameter will be chosen according to the distance $\ell-j+1$.
To see how this works, consider a change in thresholds for which the total decrease from $j$ to $\ell$ is $\nu$ and the thresholds beyond $\ell$ stay fixed.
If the total decrease up to every intermediate index is at most $\nu$ and no threshold before $j$ increases, this change has the required effect.

Take the least integer $B_*\ge5$ with $4^{B_*}>h$.
For $0\le b\le B_*$ let $m_b=4^b$, with $\eta_0=7/10$, $\eta_1=2/3$ and $\eta_b=8/(5\cdot2^b)$ for $b\ge2$.
In list $b$ take the integers $0,\ldots,m_b$, repeating $i$ with multiplicity
\[
 \omega_i=\begin{cases}
 (i+5)^2(m_b+1-i)^4,&b<5,\\
 (1+\min\{i,m_b-i\})^2,&b\ge5.
 \end{cases}
\]
For each tuple $(i_0,\ldots,i_{B_*})$ in the Cartesian product of these lists define
\[
 \Pi_b=\prod_{k=b}^{B_*}(1-\eta_k i_k/m_k)^{-1}
 \quad\text{and}\quad R_b=\xi m_b\Pi_{b+1}/\eta_b,
\]
where $\Pi_{B_*+1}=1$.
In particular $R_b$ does not depend on $i_b$.
We have $R_b/R_{b+1}\le\eta_{b+1}/(4\eta_b(1-\eta_{b+1}))<1$ and $R_{B_*}>h$.

For $q\ge0$ let $G(q)=\xi\sum_b i_b\min\{q/R_b,1\}$.
Its initial slope is $1-1/\Pi_0$, since $\xi i_b/R_b=1/\Pi_{b+1}-1/\Pi_b$.
Take $T_i=1-1/\Pi_0$ for $i<j$ and $T_{j+q-1}=G(q)-G(q-1)$ for integers $1\le q\le h-j+1$.
Concavity makes this sequence nonincreasing, and $R_0\ge1$ ensures that $T_j$ equals the initial slope.
Each $T_i$ is nondecreasing in $\xi$, since the initial slope of each summand stays fixed while its breakpoint moves to the right.

Use weight zero at labels $\ell<j$.
For $\ell\ge j$ let $q=\ell-j+1$ and use weight one if $q<R_0$.
Otherwise choose $b$ with $R_b\le q<R_{b+1}$.
Fix all entries except $i_b$ and let $X_i$ be the class of label $\ell$ when $i_b=i$.
Both endpoints of the interval for $q$ depend only on the entries with index greater than $b$, so this choice of $b$ remains valid as $i_b$ varies.

We claim that for $0\le i<m_b$, we have $X_{i+1}\subseteq X_i$ and no vertex in $X_{i+1}$ receives a charge at $i$.
Decrease $i_b$ from $i+1$ to $i$.
In $G$ the summand with index $b$ decreases by at most $\xi$ and by exactly $\xi$ on $[R_b,\infty)$.
The summands with $k>b$ stay fixed.
For $k<b$ the breakpoints move to the left, so these summands can only increase and are unchanged on $[R_b,\infty)$.

The change in the thresholds before $j$ adds the same nonnegative amount to every $\Phi_r$ with $r\ge j-1$, and no more to any earlier sum.
For $r\ge j$ the contribution from the change in $G(r-j+1)$ is at most $\lambda\xi$, with equality for every $r\ge\ell$.
Consequently $\Phi_\ell$ increases by at least as much as any other partial sum.
Every sum strictly below $\Phi_\ell$ stays strictly below it, so the rule for ties still selects $\ell$.
Its advantage over $\Phi_{x-1}$ increases by at least $\lambda\xi=\nu$ for every $x\le j$.
For the first maximum that advantage was already positive, so neither rule allows a charge at $i$.

Let $\omega_{-1}=0$ and use weight $W(\ell)=1-\omega_{i-1}/\omega_i$ at entry $i$.
By the inclusion just proved, a vertex that ever has label $\ell$ has it precisely for an initial segment $0,\ldots,d'$.
It can receive a charge at this label only at $d'$, with at most $\omega_{d'}$ repetitions.
The sum of its weights at this label is exactly $\sum_{i=0}^{d'}(\omega_i-\omega_{i-1})=\omega_{d'}$.
For fixed $\ell\ge j$ and $b$, we sum over the tuples with $R_b\le q<R_{b+1}$ by varying $i_b$ first.
We then sum over $b$ and include the terms with $q<R_0$, where the weight is one.
Summing over the labels proves the assertion at each vertex even though individual weights may be negative.
The weight at a given label depends only on the tuple and $j,\nu,\lambda$.

For $S=\sum_i\omega_i$, the averages of the weight and its square over list $b$ are
\[
 \mu_b=\omega_{m_b}/S\quad\text{and}\quad V_b=\frac1S\sum_{i=0}^{m_b}(\omega_i-\omega_{i-1})^2/\omega_i.
\]
Since $0\le\mu_b\le1$ for every such group of tuples, the average weight at each label lies in $[0,1]$.
For $b\ge5$ let $m_b=2a$.
Pairing the two occurrences of $i^2$ in the list gives
\[
 SV_b=\sum_{i=1}^a\big((2-1/i)^2+(2+1/i)^2\big)+(2-1/(a+1))^2<4m_b+8,
\]
since $\sum_{i=1}^a i^{-2}<2$ by comparison with $1/(i(i-1))$ for $i\ge2$.
Thus $S\ge2\sum_{i=1}^a i^2\ge m_b^3/12$ yields $\mu_b\le12/m_b^3$ and $V_b\le49/m_b^2$.

By the product construction, $\pi_b:=\av\Pi_b/\av\Pi_{b+1}=S^{-1}\sum_i\omega_i/(1-\eta_b i/m_b)$.
For $b\ge5$ the symmetry of the multiplicities gives average $i/m_b$ equal to $1/2$.
The chord joining the values of the convex function $(1-\eta_b x)^{-1}$ at $0$ and $1$ therefore yields $\pi_b\le(1+(1-\eta_b)^{-1})/2=(1-\eta_{b+1})/(1-\eta_b)$.
Multiplication gives $\av\Pi_5\le20/19$ and $\av\Pi_6\le40/39$, with an empty product equal to one.
Also $\Pi_5\le10/9$ since $\prod_{b\ge5}(1-\eta_b)\ge1-\sum_{b\ge5}\eta_b$.
For $b<5$ the following upper bounds for $\pi_b,\mu_b,V_b$ follow by substitution in the three finite sums.
For instance, at $b=0$ the multiplicities are $400,36$, so $\pi_0=520/436$, $\mu_0=36/436$ and $V_0=(400+364^2/36)/436$.
\[
\begin{array}{c|ccccc}
 b&0&1&2&3&4\\\hline
 \bar\pi_b&1.19267&1.16760&1.12534&1.07328&1.03812\\
 \bar\mu_b&.083&.00271&.000022&.000000062&1.2\cdot10^{-8}\\
 \bar V_b&9.36&1.554&.163&.0127&.000824
\end{array}
\]
In particular, for $\Pi=\Pi_0$ we have $\av\Pi\le(20/19)\prod_{b=0}^4\bar\pi_b<1.84$.
Using $\Pi_5\le10/9$ and $i_b\le m_b$ instead yields $\Pi<26$ and $R_1<15.5\xi$.

Let $F_{-1}=1+c$ and $F_b=\bar\mu_b+c\bar V_b$, using $\bar\mu_b=12/m_b^3$ and $\bar V_b=49/m_b^2$ for $b\ge5$.
For each tuple consider the step function equal to $F_{-1}$ on $[0,R_0)$ and $F_b$ on $[R_b,R_{b+1})$ for $b<B_*$.
It is nonincreasing since $.083+9.36c\le1+c$ and both rows decrease thereafter.
For each $\ell\ge j$, the condition $R_b\le q=\ell-j+1<R_{b+1}$ is independent of $i_b$.
Averaging first over $i_b$ therefore replaces $W(\ell)+cW(\ell)^2$ by $\mu_b+cV_b\le F_b$ there.
For $q<R_0$ the cost is exactly $F_{-1}$.
Since $1\le q\le h-j<R_{B_*}$ and the function is nonincreasing, its value at $q$ is at most its integral from $q-1$ to $q$.
Thus the sum in \eqref{eq:pulse} is at most the mean area under the function.

Up to $R_5$ the area is $\sum_{b=0}^4(F_{b-1}-F_b)R_b+F_4R_5$ by collecting the terms at each endpoint.
All coefficients are nonnegative, so we need only upper bounds on $\av R_b$.
Since $m_5/\eta_5=20480$, the mean area up to $R_5$, divided by $\xi$, is at most
\[
 \frac{20}{19}\sum_{b=0}^4(F_{b-1}-F_b)\frac{m_b}{\eta_b}
 \prod_{i=b+1}^4\bar\pi_i+\frac{40}{39}\cdot20480F_4
 <2.789+210.54c.
\]
For $b\ge5$, $m_b/\eta_b$ grows by a factor of eight and $\Pi_{b+1}\ge\Pi_{b+2}$, so $\av(R_{b+1}-R_b)\le(40/39)7\xi m_b/\eta_b$ whenever $b<B_*$.
The two terms of $F_b$ now yield geometric series with ratios $1/8$ and $1/2$.
The remaining mean area divided by $\xi$ is at most
\[
 \frac{280}{39}\cdot20480\left(\frac87\cdot\frac{12}{1024^3}+
 \frac{98c}{1024^2}\right)<.00188+13.742c.
\]
Adding the two bounds proves \eqref{eq:pulse}.
\end{proof}

\subsection{The outer intervals}\label{sec:joint}

Suppose $\kappa\ge3$ and choose the end of each arc counted by $B$ as in Section~\ref{sec:labels}.
For $\sigma\in\{+,-\}$ list the inner positions with $m_{j,\sigma}>0$ in nonincreasing order of these bounds, breaking ties arbitrarily.
Let $p_\sigma$ be their number and $w_{\sigma,i}$ the bound at entry $i$.
For a tail consider first this list, then the first interval in increasing order and finally the last interval in decreasing order.
For a head interchange the roles of the two outer intervals, keeping their respective orders.
Choose the last available position in this ordering.

If we choose inner entry $i$, all available positions are among the first $i$.
Thus $L<n_+\le i$ for a tail and $R\le n_-\le i$ for a head.
We can use Lemma~\ref{lem:pulse} with $\nu=i$ for each of its $w_{\sigma,i}$ units, using reverse coordinates for a head.
In these coordinates we select the first maximum, so the lemma allows $R=i$.

Choose $q>\tau>1$ and $0<\zeta<1$.
For $n\in\mathbb Z$ use $Z=z_n$ with coefficient $p_n=(q-1)q^{-|n|}/(q+1)$, where
\[
 z_n=1-(1-\zeta)\tau^{-n}\quad\text{and}\quad z_{-n}=\zeta \tau^{-n}\quad(n\ge0).
\]
At each inner entry $i$ take the list in Lemma~\ref{lem:pulse} with $\nu=i$ and
\[
 \lambda=\frac{\min(1-Z,1-\zeta)}{p_+}\quad\text{for tails}
 \quad\text{and}\quad
 \lambda=\frac{\min(Z,\zeta)}{p_-}\quad\text{for heads}.
\]
Choose one tuple at each entry independently, retaining multiplicities.
Their ranges and multiplicities depend only on $h$, so we can keep the tuples fixed when $n$ changes and recompute their sequences with the new $\lambda$.
Let $T^+$ be the average of the tail sequences and $T^-$ the average of the head sequences reflected back to the original order.
Take an empty average to be zero.
Use the thresholds
\[
 \theta_b=Z+\min(1-Z,1-\zeta)T_b^+-\min(Z,\zeta)T_b^-.
\]
They lie in $(0,1)$ and are nonincreasing in $b$, since $T^+$ is nonincreasing and $T^-$ is nondecreasing.
With $n$ and all other tuples fixed, each sequence has coefficient $\lambda$ in its own direction as required by Lemma~\ref{lem:pulse}.

Consider a unit at position $j$ of the first interval.
For a head we use weight one on the first $e=j+1$ labels since $x\le j$.
For a tail let $e=j+1+p_+$.
Every available position is either in $[x,j]$ or on the inner list, by the choice of $j$.
Thus $L<n_+\le e-x$ and $\Phi_{x-1}(u)\le x$, so the maximum of the partial sums at $u$ is at most $e$.
For a head in the last interval the same bound holds in reverse coordinates with $e=h-j+p_-$, since $R\le n_-$ suffices.

Fix the indices in the lists and let $a=1-\max_b T_b^+$.
Every tail sequence attains its maximum $1-1/\Pi$ at index zero.
Thus $a$ is the average of the reciprocals $1/\Pi$ on the tail list, or one for an empty list.
In particular, $a$ does not depend on $n$.
By convexity, $1/a$ is at most the average of the corresponding values of $\Pi$, so $\av(1/a)\le1.84$.
For $Z'\ge Z\ge\zeta$, let primes denote the new values.
Each tail sequence is nondecreasing in $\xi$ and each head sequence stays fixed, so
\[
 \theta'_b-\theta_b=(Z'-Z)(1-T_b^+)+(1-Z')(T_b^{+\prime}-T_b^+)\ge a(Z'-Z).
\]
For $Z\le Z'\le\zeta$, the tail sequences stay fixed and the head sequences are nonincreasing as $Z$ increases.
In this range $\theta_b=Z(1-T_b^-)+(1-\zeta)T_b^+$, so again no threshold decreases.

For $n^*=\max\{n,0\}$ change $n$ to $n^*+1$.
The step from $n^*$ to $n^*+1$ alone increases every threshold by at least $\Delta=a(1-\zeta)\tau^{-n^*}(1-1/\tau)$.
At the new maximizing index $\ell$ the new partial sum is nonnegative, so
\begin{equation}\label{eq:move}
 (\ell+1)\Delta\le\Phi_\ell(u)-\Phi'_\ell(u)\le\Phi_\ell(u)\le e.
\end{equation}
Transfer the charge to the first $\lfloor e/\Delta\rfloor$ labels at $n^*+1$ with weight $p_n/p_{n^*+1}$.
For the last interval reverse the construction, replacing $n,\zeta$ by $-n,1-\zeta$.

For the rest of this section use $q=36$ and $\tau=6$.
Let $A_0$ bound the sum of the mean outer weights over the labels, and let $M_0$ bound the total outer weight at a single label in any labeling.
Here and below the outer weights count only the contribution to $B$.
The weight for $B_0$ will be added separately.
For a transferred unit on the left, the sum of the mean weights is at most $\av(e/\Delta)$, since the factor $p_n/p_{n^*+1}$ accounts for the change of index.
Since $\av 6^{n^*}=36/37+(35/37)\sum_{n\ge1}6^{-n}=43/37$ and the tuples have the same multiplicities at every $n$, the contribution is at most $e(43/37)(6/5)\av(1/a)/(1-\zeta)$.
This also bounds the contribution of a unit used directly on the first $e$ labels.
On the tail list $\av\xi=(43/37)i p_+/(1-\zeta)$ at entry $i$.
Reversal gives the other bounds in the table.
The last row assumes that only tails occur on the inner lists, so the analogue of $a$ at the right end is one.
\[
\begin{array}{c|ccc}
 \zeta&\text{left per }e&\text{right per }e&\av\xi\text{ per }i p_\sigma\\\hline
 1/2&5.14&5.14&2.33\\
 1/4&3.43&5.58&1.56
\end{array}
\]
Transfers from $n\le0$ all arrive at index one and their combined weight per unit is at most $\sum_{n\le0}p_n/p_1=36^2/35<38$.
Each larger positive index receives weight at most $36$ per unit, and the same bounds hold at the opposite end by reversal.
Let $C_{\mathrm{in}}$ and $C_{\mathrm{out}}$ count the inner and outer units, respectively.
The left and right transfers go to positive and negative indices, respectively.
At any index at least one outer unit therefore has weight at most one, so we can take $M_0=38(C_{\mathrm{out}}-1)+1$.

Let $A_1$ be the last entry of the chosen row and let $S_r=\sum_\sigma p_\sigma\sum_i i w_{\sigma,i}^r$ for $r=1,2$.
At each label let $Y$ be the outer weight and $X$ the sum of the inner weights and the constant weight for $B_0$.
For fixed $n$, let $\av_n$ denote the average over all tuples.
An inner entry of multiplicity $w=w_{\sigma,i}$ contributes $wW_{\sigma,i}$ to $X$, where $W_{\sigma,i}$ depends only on its own tuple by Lemma~\ref{lem:pulse}.
These contributions are independent at a fixed label, even though the label of a given vertex depends on all the tuples.
By Lemma~\ref{lem:pulse}, $0\le\av_n X\le2C$.
The constant weight for $B_0$ has variance zero, and the other variances add by independence, so
\[
 \av_n X^2=(\av_n X)^2+\av_n(X-\av_n X)^2\le2C\av_n X+\sum_{\sigma,i}w_{\sigma,i}^2\av_n W_{\sigma,i}^2.
\]
For the other terms we need only $X\le2C$ and $0\le Y\le M_0$, which imply $2XY+Y^2\le(4C+M_0)Y$.

Let $\varphi=1+C/E_g$.
Whenever $5C\le E_g$, the contribution of an inner entry to this bound on $\Psi$ is at most
\[
 \sum_\ell\av\left(\varphi w W_{\sigma,i}(\ell)+\frac{w^2W_{\sigma,i}(\ell)^2}{2E_g}\right)
 \le A_1 i p_\sigma\left(2.8\varphi w+\frac{225w^2}{2E_g}\right)
\]
by \eqref{eq:pulse} with $c=w/(2\varphi E_g)\le1/10$ and $\av\xi\le A_1 i p_\sigma$.
Summing over the entries and adding the weights for $B_0$ and the outer intervals yields
\begin{equation}\label{eq:balance}
 \Psi\le\varphi(C+2.8A_1 S_1)+\frac{225A_1 S_2}{2E_g}
       +\left(1+\frac{4C+M_0}{2E_g}\right)A_0.
\end{equation}

\subsection{Completion of the proof}

Suppose $\kappa\ge3$.
Since $M$ has nondecreasing differences, the sum of the bounds $M(b_I)$ cannot decrease when we transfer one unit from a smaller argument greater than one to a largest argument.
Repeating until all but one argument equal one gives $C\le M(g-\kappa+1)+\kappa-1\le M(g-2)+2$.
Each outer unit has $e\le d-1$ since $e$ counts at most the positions in its own interval and the inner positions.

Each inner list has length $p_\sigma\le d-2$.
Pairing the first and last entries of each nonincreasing list, then the second and penultimate entries, and so on, gives $\sum_i iw_i\le(p_\sigma+1)\sum_i w_i/2$, where $w_i=w_{\sigma,i}$.
Also $iw_i\le\sum_{j=1}^i w_j\le C_{\mathrm{in}}\le C-2$, since each outer interval contributes at least one unit.
Hence
\[
 S_1\le\binom{d-1}{2}C_{\mathrm{in}}
 \quad\text{and}\quad
 S_2\le(d-2)(C-2)C_{\mathrm{in}}.
\]
For $g\ge5$ take $\zeta=1/2$, so $A_0\le5.14(d-1)(C-C_{\mathrm{in}})$.
The ratios $M(n+1)/M(n)$ equal $13/6$ at $n=3$ and are at most $24/13$ for $n\ge4$, since $24M(n)-13M(n+1)=(n-4)(22n-41)$.
As $2E_5>1066$ and $e^\gamma>3.51$, we have
\[
 \frac{C}{2E_g}\le\frac{8}{1066}
 \quad\text{and}\quad
 \frac{C-2}{2E_g}\le\frac{6}{1066}.
\]
In particular $5C<E_g$ and $\varphi<1.02$.
Since $C_{\mathrm{in}}\ge1$ and hence $M_0\le38(C-2)+1$, the coefficient of $A_0$ in \eqref{eq:balance} is at most $1+261/1066$.
With $A_1=2.33$, $2.8\cdot1.02 A_1/2<3.33$ and $225A_1\cdot6/1066<3$, we obtain
\[
 \Psi\le1.02C+6.5(d-1)(C-C_{\mathrm{in}})
       +\big(3.33(d-1)+3\big)(d-2)C_{\mathrm{in}}.
\]
If $d<g$, first increase $d$ to $g-1$ and use $C\le M(g-2)+2$.
If $d=g$, then $C=g$.
In both estimates $d\ge4$ after substitution, so the coefficient of $C_{\mathrm{in}}$ is positive.
Replacing $C_{\mathrm{in}}$ by $C-2$ therefore gives the common bound
\[
 1.02C+13(d-1)+(3.33d-.33)(d-2)(C-2).
\]
For $g=5$ the pairs $(d,C)=(4,8),(5,5)$ yield bounds below $205$.
For $g=6$ the pairs $(5,15),(6,6)$ yield bounds below $705$.
The bounds for $\kappa=1,2$ in Section~\ref{sec:labels} are smaller than $193$ at $g=5$ and $477$ at $g=6$.

For $g\ge6$ each bound on $C$, $C-2$ or $M(g)$ grows by a factor at most $24/13$ per step.
The ratios with denominator $E_g$ in Section~\ref{sec:labels} decrease.
Each remaining term contains at most one factor from $M$, $C$ or $C-2$ and at most two linear factors, each growing by a factor at most $4/3$.
Thus the bounds grow by a factor at most $(24/13)(4/3)^2<e^\gamma$, whereas the right side of \eqref{eq:test} grows by a factor greater than $e^\gamma$.

It remains to consider $g=4$ and $\kappa\ge3$.
Here $C\le5$ and $2E_4>304$, so \eqref{eq:balance} holds.
If both inner lists are nonempty, there are two additional arcs in the inner intervals.
If these two arcs occur at one position, each list has one entry and their sum is at most $M(2)=3$.
If they occur at different positions, each position contributes one unit by Lemma~\ref{lem:bits}, so the two lists each have a single entry of size one.
Thus $S_1\le3$, $S_2\le5$ and each end has one unit with $e\le2$.
Taking $\zeta=1/2$ gives $A_0\le4\cdot5.14$ and $M_0\le39$, so \eqref{eq:balance} yields $\Psi<59$.

Suppose only one inner list is nonempty.
If it is the head list, reverse the arcs and the order and replace $a_b$ by $1-a_{h-b}$ before choosing the thresholds.
This interchanges the two lists, so we may assume only the tail list is nonempty and take $\zeta=1/4$.
If there is one additional arc in the inner intervals, then $S_1=S_2=1$ and $M_0\le115$.
The interval with two additional arcs has either at most three units at one position or one unit at each of two positions.
Its sum of $e$ is at most six on the left or three on the right.
Thus $A_0\le\max\{6\cdot3.43+5.58,2\cdot3.43+3\cdot5.58\}<26.2$, giving $\Psi<49$.
If there are two additional arcs in the inner intervals, then $M_0\le39$ and $A_0\le3\cdot3.43+5.58<16$.
If there is one inner position, its bound is at most $M(2)=3$.
If there are two inner positions, Lemma~\ref{lem:bits} gives one unit at each.
The list therefore consists of a single entry of size at most three or of two ones.
Hence $(S_1,S_2)$ is bounded coordinatewise by $(3,9)$ or $(6,6)$, respectively, and \eqref{eq:balance} yields $\Psi<59$.
This completes the proof of Proposition~\ref{prop:large}.

\section{Reduction to two families of oriented trees}\label{sec:few}

Throughout this section let $T$ be an oriented tree of order $t$ with $2\le g\le3$, and let $k\ge K(t)$.
Use the notation of Section~\ref{sec:large}, in particular the graph $F=A[V']$ and the positions $0,\ldots,h-1$ after removing the two end paths.

If $c_i\le2$ for every $i$, joining the main paths in the proof of Lemma~\ref{lem:bits} by the intervening arcs yields a directed path $v_0\to\cdots\to v_h$ through the specified ends.
We call it the main path.
An additional leaf $w$ at position $i$ is an outleaf if $v_i\to w$ and an inleaf if $w\to v_{i+1}$.
Reversing every arc of a colored tournament shows that $T$ and its reverse have the same oriented Ramsey number.

\begin{proposition}\label{prop:few}
We have $r(T,k)\le m^k$ unless $T$ or its reverse has one of the following forms after the two end paths are removed.
\begin{enumerate}
\item $g=2$ and the main path has an outleaf at $0$ and an inleaf at $h-1$, where $h\ge3$.
\item $g=3$ and the main path has outleaves at $0,j$ and an inleaf at $h-1$, where $2\le j\le h-3$.
\end{enumerate}
\end{proposition}

Figure~\ref{fig:path} illustrates the second case with $h=7$ and $j=3$.
Here the arc of the inleaf ends at $v_7$, but its position is $6$, the height of its tail.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.35cm,y=1cm,>=stealth,vertex/.style={circle,draw,fill=white,inner sep=1.85pt,line width=.65pt}]
\foreach \i in {0,...,7}{\node[vertex,label=below:$v_{\i}$] (v\i) at (\i,0) {};}
\foreach \i [evaluate=\i as \j using int(\i+1)] in {0,...,6}{\draw[->,line width=.65pt] (v\i)--(v\j);}
\foreach \i in {1,4,6}{\node[vertex,fill=black] (w\i) at (\i,.9) {};}
\draw[->,line width=.65pt] (v0)--(w1);
\draw[->,line width=.65pt] (v3)--(w4);
\draw[->,line width=.65pt] (w6)--(v7);
\foreach \i in {0,3,6}{\node at (\i+.5,-.86) {\small $c_{\i}=2$};}
\end{tikzpicture}
\caption{The three additional leaves in the second case of Proposition \ref{prop:few} for $h=7$ and $j=3$ are shown in black.}
\label{fig:path}
\end{figure}

\noindent\textbf{Proof.}\enspace%
Let $D$ be an oriented graph of positive order containing no copy of $T$.
Use $P,V',Q,F$ and the labels of weight zero on $P,Q$ from Section~\ref{sec:labels}.
By Lemma~\ref{lem:count} it suffices to verify \eqref{eq:cost} with $\Psi<(E_g-1)/(2\gamma)$.

\subsection{The order within a label class}

Suppose the additional arcs are leaf arcs at distinct positions.
In Lemma~\ref{lem:bits} each leaf and its main path arc form a piece.
If $u\to v$ is exceptional at an outleaf position $i$, then $v$ is the earliest outneighbor of $u$ in $F$.
Indeed, an earlier outneighbor could serve as the leaf, giving $v\in U_{i+1}$ since $u\in U_i$, contrary to \eqref{eq:bad}.
Likewise, at an inleaf position $u$ is the latest inneighbor of $v$ in $F$.
Thus even across different outleaf positions a tail determines the exceptional arc, and similarly for heads at inleaf positions.

\begin{lemma}\label{lem:key}
Let $E'$ be a set of internal forward arcs.
Suppose that in each class the arcs of $E'$ all go to the earliest outneighbor of their tail in $F$, or all come from the latest inneighbor of their head in $F$.
Each class can be reordered so that every internal backward arc becomes forward and at least half of the arcs of $E'$ in that class remain forward.
Consequently
\begin{equation}\label{half}
 e_H(D[V'])\le B+B_0-\tfrac12|E'|.
\end{equation}
\end{lemma}

\begin{proof}
By reversal consider a class of the first type.
Color its vertices with two colors in reverse order, giving each tail in $E'$ the color opposite to that of its unique successor there.
Select the arcs whose tails have the more frequent color among the tails, breaking ties arbitrarily.
This selects at least half the arcs, and no selected head is a selected tail.
The coloring is possible since each tail has at most one successor in $E'$ and that successor has already been colored when the tail is reached.

Reverse the class order and move the selected tails immediately before their respective heads, grouping tails with the same head in any order.
Each move is towards the beginning.
For an originally backward arc $v\to x$, only moving $x$ could put $x$ before $v$.
But by Section~\ref{sec:prelim} there is a forward path from $x$ to $v$ in $F$, necessarily of length at least two.
Thus the earliest outneighbor of $x$ precedes $v$ originally and follows $v$ after reversal, so moving $x$ cannot take it past $v$.
Hence $B'\le B_0-|E'|/2$ in \eqref{eq:order}.
\end{proof}

For the labels of Section~\ref{sec:labels}, \eqref{eq:gaps} makes each internal forward arc exceptional at its label.
When the additional arcs are leaves at distinct positions, we may therefore use all such arcs as $E'$ and obtain $e_H(D[V'])\le B+B_0/2$.

\subsection{Additional arcs at distinct positions}

For $g=3$ we may assume $\kappa=3$ by Proposition~\ref{prop:large}.
Thus the three additional arcs are leaves at pairwise nonconsecutive positions by Lemma~\ref{lem:bits}.
For $g=2$ and $d=2$ the same decomposition gives two leaves or a path of length two.
In the path case the two assignments are both to tails or both to heads, according as the paths in the piece share their initial or terminal vertex.

Suppose that, after reversal if necessary, exceptional arcs at the last position are assigned to tails.
Let $j$ be the penultimate position in $J$.
We can deal with the last position separately, irrespective of its distance from $j$.
At each vertex let $y$ be the last index with $a_y=1$.
If $y>j$, use $y$ as its label.
On the remaining vertices use labels $0,\ldots,j$ for the sequence $a_0,\ldots,a_{j+1}$, which starts with one and ends with zero.
For an arc counted by $B$ with tail label $y>j$, the last one at the head occurs no later than $y$.
Thus the arc is exceptional at $y$.
Hence $y=h-1$, and weight two there covers these arcs in $B+B_0$ since each tail is assigned at most one.

All other arcs counted by $B$ have both ends in the remaining group.
For $g=2$ we have $j=0$, so every such arc is exceptional at zero and weight two there suffices.
For $g=3$ the restricted sequence has two exceptional positions $0,j$ with one unit each.
Case 2 of Section~\ref{sec:labels} with $C=2$ and $e=1$ gives weights at most eight with total mean at most $2\cdot2.711$ on this group.
Here Case 2 bounds only this group's contribution to $B+B_0$.
We compare the orders on all of $D[V']$ in \eqref{eq:order}.
The two groups use disjoint labels, so $W^2\le8W$ and $\Psi\le(2+2\cdot2.711)(1+4/E_3)<8.2<(E_3-1)/(2\gamma)$.

Otherwise the first leaf is an outleaf and the last an inleaf.
For $g=3$ we may reverse to make the middle leaf an outleaf, giving the second exception of Proposition~\ref{prop:few}.
For $g=2$ the first exception covers $h\ge3$, leaving only $h=2$.
Label $X=V'\setminus U_1$ and $Y=U_1$ by zero and one.
The $B-B_0$ forward arcs from $Y$ to $X$ are exceptional at both positions and hence form a matching.
Internal forward arcs are unique per tail in $X$ and per head in $Y$, so Lemma~\ref{lem:key} gives
\[
 e_H(D[V'])\le\tfrac32|V'|+\min\{|X|,|Y|\}\le2|V'|.
\]
In both resolved cases with $g=2$ two labels of weight two give $\Psi=4+4/E_2<4.33<(E_2-1)/(2\gamma)$.

\subsection{Two additional arcs at one position}

Now $g=2$ and $h=1$.
Write $E^+$ for the arcs in $F$ to the earliest outneighbor of each tail and $E^-$ for those from the latest inneighbor of each head.
Put $M_*=\max\{|E^+|,|E^-|\}$.
We show that $e(F)\le2M_*$.
For a star all three arcs have the same direction at the center.
Three neighbors in this direction would realize the piece, taking the latest outneighbor or earliest inneighbor as the specified leaf.
Thus each of the at most $M_*$ vertices with a neighbor in this direction contributes at most two arcs.

Otherwise write the piece as $p\to q\leftarrow z\to w$.
At each tail with an outgoing arc mark the arc to its earliest outneighbor if $q$ is specified last, and to its latest otherwise.
At each head with an incoming arc mark the arc from its earliest inneighbor if $p$ is specified first, and from its latest otherwise.
For any unmarked $u\to v$, map $z,q$ to $u,v$ and use the marks at $u,v$ for $w,p$, respectively.
The marks put $p,z$ and $q,w$ in the prescribed relative orders.
Since the image of $p$ precedes $v$ and that of $w$ follows $u$, this gives the forbidden copy unless $p,w$ have the same image strictly between $u$ and $v$.
This requires the specified pair to be $(z,q)$, so in all other cases $e(F)\le|E^+|+|E^-|$.

For $(z,q)$ the marked arcs form $E^+\cup E^-$.
For an unmarked $u\to v$, consider the outneighbors of $u$ and the inneighbors of $v$ strictly between $u$ and $v$.
Both sets are nonempty by the marking rule, and distinct choices would realize the piece.
Thus both sets consist of the same vertex $y$.
Thus $u$ determines $v$ as its second earliest outneighbor, and $v$ determines $u$ as its second latest inneighbor.

We inject these unmarked arcs into $E^+\cap E^-$.
If $y$ has outdegree one in $F$, use $y\to v$.
Otherwise use $u\to y$.
The first arc is in $E^+$ by the degree condition and in $E^-$ by the choice of $y$.
The second is in $E^+$ by the same choice.
The first choice recovers $v$ and the second recovers $u$, so each rule is injective.
Their images are disjoint since the tails have outdegree one in the first case and at least two in the second.
It remains only to prove $u\to y\in E^-$ in the second case.
If $u<z'<y$ with $z'\to y$, map $(z,q,p,w)$ to $(u,y,z',v)$.
Attach the initial path at $u$ as in Section~\ref{sec:large}.
For a nonempty terminal path, start at $y$ with any forward outneighbor in $F$ other than $v$ and continue for $s_{\mathrm R}-1$ steps in $A$.
This is possible by the definition of $V'$ and cannot use $v$, since its predecessor would lie in $(y,v)\subseteq V'$, contradicting the choice of $y$.
This gives a copy of $T$, proving the assertion.

Hence $e(F)\le |E^+\cup E^-|+|E^+\cap E^-|\le2M_*$.
Using a single label on $V'$ and the larger of $E^+,E^-$ in Lemma~\ref{lem:key} gives
\[
 e(D[V'])\le2e(F)-M_*/2\le7|V'|/2.
\]
Weight $7/2$ gives $\Psi=7/2+49/(8E_2)<4<(E_2-1)/(2\gamma)$, completing Proposition~\ref{prop:few}.

\section{\texorpdfstring{The case $g=2$}{The case g=2}}\label{sec:two}

\begin{theorem}\label{g2all}
Let $T$ be an oriented tree of order $t$ with $g=2$.
If $k\ge K(t)$, then $r(T,k)\le(t-1)^k$.
\end{theorem}

\noindent\textbf{Proof.}\enspace%
By Proposition~\ref{prop:few}, after reversing all arcs if necessary, we need only consider a path $v_0\to\cdots\to v_s$ with additional arcs $v_a\to x_1$ and $x_2\to v_{a+h}$, where $a,b\ge0$, $h\ge3$ and $s=a+h+b$.
Let $D$ be an oriented graph of positive order containing no copy of $T$, and use $P,V',Q$ and $F=A[V']$ as in Section~\ref{sec:labels}.
Thus each vertex of $V'$ ends a forward path of length $a$ and starts one of length $b$.
The $a$ labels of $P$ precede the labels $0,\ldots,\ell$ of $V'$, where $\ell=h-1$, and the $b$ labels of $Q$ follow them.
We first confine internal forward arcs to labels $0,\ell$ and then modify one end class to reduce its contribution to \eqref{eq:order}.

\subsection{Vertex labels}

Let $U_1$ consist of the vertices $v\in V'$ with two distinct vertices $u,w\in V'$ before $v$ such that $u\to v,u\to w$ lie in $D$ and a path of length $a$ in $A$ ends at $u$ avoiding $w$.
In particular, $w$ may precede $u$.
Define $V'\setminus U_\ell$ by the same rule with arcs and order reversed and $a,b$ interchanged.
A path of length $h-2$ in $F$ from $U_1$ to $V'\setminus U_\ell$ would represent $v_{a+1},\ldots,v_{a+h-1}$.
The two definitions supply the remaining vertices of $T$ strictly before and after this path, a contradiction.

Take $U_i=N_F^+(U_{i-1})$ for $2\le i<\ell$ and write $a_i=\ind_{U_i}$ for $1\le i\le\ell$, with $a_0=1$ and $a_h=0$.
Since $\ell-1=h-2$, each arc $u\to v$ of $F$ satisfies $a_i(u)\le a_{i+1}(v)$ for $1\le i<\ell$.
If $a_1(v)=0$, then $v$ is the earliest outneighbor of $u$ in $F$, since any earlier forward outneighbor could serve as $w$.
Likewise, if $a_\ell(u)=1$, then $u$ is the latest inneighbor of $v$.
These properties and the two end definitions are preserved by reversal with $a_i$ replaced by $1-a_{h-i}$.
Throughout the proof reversal keeps $V'$ fixed, interchanges $P,Q$ and $a,b$, and reflects labels by $j\mapsto\ell-j$.
The restrictions on path lengths in $P,Q$ are symmetric and we no longer need the recursion for the intermediate sets.

At each vertex set $S_j=\sum_{i=1}^j(2a_i-1)$ for $0\le j\le\ell$ and $\mu=\max_j S_j$.
Let $\delta$ count the initial ones in $a_1,\ldots,a_\ell$.
For $n\ge0$ let $H_n^+$ be the first maximizing index if $\mu>n$, and $\delta$ otherwise.
Define $H_n^-$ by reversal.
The reversed sums are $S_{\ell-j}-S_\ell$, with maximum $\nu=\mu-S_\ell$.
Thus $H_0^+,H_0^-$ are the first and last maximizing indices, and $\{H_0^+=0\}=\{\mu=0\}$, $\{H_0^-=\ell\}=\{\nu=0\}$.
Every label $j$ chosen by either rule has $a_j=1$ and $a_{j+1}=0$.

\begin{claim}\label{cl:twochange}
For $u\to v$ in $F$ with $y=H_n^+(u)\ge H_n^+(v)=x$, charge the tail if $x=0$ and $\mu(u)\le n+1$.
Otherwise charge the head, in which case $y=\ell$ and $\nu(v)=0$.
For $y=H_n^-(u)\ge H_n^-(v)=x$, charge the head if $y=\ell$ and $\nu(v)\le n+1$, and otherwise the tail, in which case $x=0$ and $\mu(u)=0$.
\end{claim}

\begin{proof}
By reversal it suffices to treat $H_n^+$.
If $y<\ell$ and $\mu(u)\le n$, then $y=\delta(u)$ forces entries $2,\ldots,y+1$ at $v$ to be ones.
As $a_{x+1}(v)=0$ and $x\le y$, we have $x=0$ and charge the tail.
In all remaining cases $y$ is the first maximizing index, since $\delta(u)=\ell$ also implies this.
Put $\epsilon=\ind_{\{y=\ell\}}$ and $r=y-\epsilon$.
Then $S_r(u)=\mu(u)-\epsilon$.
For $1\le j\le y$ we have $S_{j-1}(u)\le\mu(u)-1$ by the choice of the first maximum.
Summing $a_i(u)\le a_{i+1}(v)$ from $i=j$ to $r$ gives
\[
 S_{r+1}(v)-S_j(v)\ge S_r(u)-S_{j-1}(u)\ge1-\epsilon
 \quad(1\le j\le y).
\]
Also $S_{r+1}(v)\ge S_1(v)+\mu(u)-\epsilon$.

If $y<\ell$, no positive $x\le y$ can maximize at $v$.
Nor can $x=\delta(v)>0$ with $\mu(v)\le n$, since then $S_{y+1}(v)\ge1+\mu(u)>n$.
Thus $x=0$.
This forces $\mu(v)\le n$, since otherwise $x$ would attain a positive maximum.
Consequently $n\ge\mu(v)\ge\mu(u)-1$, as needed for a tail charge.
If $y=\ell$, then $S_\ell(v)$ dominates every sum of positive index.
For $x>0$ this includes $S_x(v)>0$, and for $x=0$ with no tail charge we have $S_\ell(v)\ge\mu(u)-2\ge0$.
Hence $\nu(v)=0$ whenever the head is charged.
\end{proof}

A tail charge requires $x=0$ and a head charge $y=\ell$, so each vertex receives at most one of each.
Equal labels $j$ require $a_j(u)=1$ and $a_{j+1}(v)=0$, possible only at the two ends.
Thus Lemma~\ref{lem:key} bounds $e_H(D)$ by the charges plus half a unit per vertex at labels $0,\ell$.

\subsection{The two end classes}

We pair $H=H_0^-$ with a modification $\widetilde H=\widetilde H_0^-$ to save the half unit at zero in the latter.
Reversal gives the corresponding positive pair.
Write $X=\{H=0\}$ and $Z=\{H=\ell\}=\{\nu=0\}$.
For $v\in X$, all $S_j(v)$ with $j>0$ are negative, so $a_1(v)=a_2(v)=0$.
Each vertex of $V'$ therefore sends at most one forward arc into $X$, and a vertex of label one sends none by $a_1(u)\le a_2(v)$.

Let $Y$ consist of the vertices of $V'\setminus X$ starting a path of length $b$ in $A$ avoiding $X$, and put $G=V'\setminus(X\cup Y)$.
Use the $b$ labels of $Q$ on $Q\cup G$ by decreasing longest path length starting in $A[Q\cup G]$.
No path of length $b$ there can start in $Q$ by construction or in $G$ by definition.
Nor can a forward arc go from $G$ to $Y$, since it could be followed by the path witnessing membership in $Y$.

Starting with $P$, scan $X$ in order, adding each vertex if this creates no forward path of length $a$.
On the resulting set $P'$ use the $a$ labels of $P$ by increasing longest path length ending in $A[P']$.
Each $z\in S=X\setminus P'$ ends a forward path of length $a$ with all previous vertices in $P'$, since $z$ was last when tested.
These constructions include $a=0$ or $b=0$, when the corresponding enlarged part is empty.
If $z\in S$ sends a forward arc to $v\in X$, it has no backward outneighbor in $S$, since such a neighbor could serve as $w$ in the definition of $U_1$.

For each $z\in S$ with at least two backward outneighbors in $S$, mark all of them.
Let $M$ be the set of sinks in the subdigraph of $F$ induced by the marked vertices.
Then $M$ is independent in $F$.
Give $S\setminus M$ label zero and place its unmarked vertices first, preserving the order in each group.
Each marked vertex outside $M$ sends its unique forward arc into $X$ to a marked vertex and has no backward outneighbor in $S$.
Thus no forward arc is lost and only arcs between unmarked vertices can remain backward.
Each such tail has just one backward outneighbor in $S$ by the marking rule and sends no forward arc into $X$.
Consequently $|S|$ covers both $B'$ at zero and all forward arcs from $S$ to $X$.

Give $M$ label one.
In $Y$ raise an old label $i<\ell$ by one if a forward path from $M$ reaches the vertex through old labels $0,1,\ldots,i$, with all vertices after the first in $Y$.
Keep all other labels in $Y$.
Put $Z'=\{\widetilde H=\ell\}$, consisting of $Y\cap Z$ and the vertices raised from $\ell-1$, since $\ell\ge2$.

We claim that
\begin{equation}\label{eq:paired}
 e_H(D)+e_{\widetilde H}(D)
 \le 2\big(|\{\mu=0\}|+|\{\nu=1\}|\big)
       +\tfrac12|X|+\tfrac32\big(|Z|+|Z'|\big).
\end{equation}
For $H$, Claim~\ref{cl:twochange} charges tails with $\mu=0$ and heads with $\nu=1$ or in $Z$.
Together with the half units at $X,Z$, this accounts for $|\{\mu=0\}|+|\{\nu=1\}|+|X|/2+3|Z|/2$ on the right.
For $\widetilde H$ apply \eqref{eq:order} to all of $D$.
Forward arcs from $P'$ or into $Q\cup G$ increase, and forward arcs leaving $Q\cup G$ can go only to $X$.
The bound $|S|$ above uses tails with $\mu=0$ in $S$.
Every forward arc from $M$ to $Y$ increases, since successors of old label one are raised.
For arcs from $Y\cup G$ to $X$ and within $Y$, retain the old charges whenever the old tail label was at least the old head label.
These use tails outside $S$, and any retained head in $Z$ lies in $Y\cap Z\subseteq Z'$.

In $Y$, every arc of $F$ with old tail label below $\ell$ had increasing labels by Claim~\ref{cl:twochange}, since a tail charge requires a head in $X$.
If the old labels differ by one and the tail is raised, the head is also raised unless already at $\ell$.
Thus a newly counted arc $w\to v$ has old labels $\ell-1,\ell$ and both ends in $Z'$.
There are no internal forward arcs in the intermediate classes, since no vertex of old label one sends a forward arc into $X$ and $M$ is independent in $F$.
Reversing the order in these classes and those of $P',Q\cup G$ therefore adds nothing to $B'$.
In $Z'$ apply Lemma~\ref{lem:key} to the internal forward arcs with tails in $Z$.
Each comes from the latest inneighbor of its head, so they contribute at most $|Z'|/2$ to $B'$.

Every other internal forward arc of $Z'$ has its tail raised from $\ell-1$, so its old labels were $\ell-1,\ell$ by Claim~\ref{cl:twochange}.
If there are $a'$ such arcs, they contribute $a'$ to $B$, and $Z'$ contributes at most $|Z'|/2+a'$ to $B'$.
To cover both counts for each such arc $w\to v$, we show that $w$ is the latest inneighbor of $v$ in $F$ outside $X$.
The path raising $w$ starts at some $u\in M$ and has length $\ell-1=h-2$.
Choose $z\in S$ that marked $u$.
The path of length $a$ ending at $z$ with earlier vertices in $P'$, followed by $z\to u$, represents $v_0,\ldots,v_{a+1}$, and a second backward outneighbor of $z$ in $S$ represents $x_1$.
Continue through $Y$ to $w$ and then $v$, using only vertices outside $P'\cup X$.
Any later inneighbor of $v$ in $F$ outside $X$ lies between $w$ and $v$ and could serve as $x_2$.
The path of length $b$ from $v$ avoiding $X$ would then complete $T$.
Indeed, $z,u$ and the image of $x_1$ are distinct vertices of $S$, and the vertices following $u$ on the path, with the image of $x_2$ listed between $w$ and $v$, form a strictly increasing sequence outside $P'\cup X$.

Thus these arcs have distinct heads in $Z\cap Z'$.
For each such $w\to v$, the latest inneighbor of $v$ in $F$ belongs to $X\cup\{w\}$ and hence lies outside $Z$.
Neither labeling uses an old head charge at $v$, since that would require a latest inneighbor in $Z$.
Hence
\[
\begin{aligned}
 e_H(D)&\le |\{\mu=0\}|+|\{\nu=1\}|+|Z|-a'+\tfrac12(|X|+|Z|),\\
 e_{\widetilde H}(D)&\le |\{\mu=0\}|+|\{\nu=1\}|+|Y\cap Z|-a'+2a'+\tfrac12|Z'|.
\end{aligned}
\]
The two unused units at each such $v$, one from each end class $Z,Z'$, cover both counts of $w\to v$.
Adding the inequalities and using $Y\cap Z\subseteq Z'$ proves \eqref{eq:paired}.

\subsection{Completion of the proof}

For each sign use coefficients $p_n=(1-q)q^n$ with $q=1/7$ and $n\ge0$, splitting $p_0$ equally between the original and modified labelings.
Index $j$ denotes label $j$ for the positive sign and $\ell-j$ for the negative sign.
Allow half a unit at index zero and, except in the modification, at index $\ell$.
These are exactly the half units in \eqref{eq:paired} and its reversal for $n=0$.

Count tails for both signs using positive labelings and heads by reversal using negative labelings, before averaging the signs equally.
The tail bound is
\[
 \sum_{n\ge0}p_n|\{\mu\le n+1\}|+q|\{\mu=0\}|
 +\tfrac{p_0}2\big(|\{H_0^+=0\}|+|\{\widetilde H_0^+=0\}|\big).
\]
Indeed, for $n\ge1$ the two signs count $\mu\le n+1$ and $\mu=0$ by Claim~\ref{cl:twochange}.
The latter coefficients sum to $\sum_{n\ge1}p_n=q$.
At $n=0$ we multiply \eqref{eq:paired} and its reversal by $p_0/2$.
The terms $2|\{\mu=0\}|$ and $2|\{\mu=1\}|$ from the two inequalities then contribute $p_0|\{\mu\le1\}|$.
In the reversed inequality the two classes at label zero have coefficient $3/2$ each before multiplication.
Removing the half units leaves the last term in the displayed bound.

On $\{\mu\le n+1\}$ we have $H_{n+1}^+=\delta\le\mu\le n+1$.
If $\delta=n+1$, the first $n+1$ entries are ones, so the first maximum occurs at $n+1$ and $H_0^+=n+1$.
Thus we may use weight $p_n/p_{n+1}=7$ at indices below $n+1$ of $H_{n+1}^+$ and $2p_n/p_0=2q^n$ at $n+1$ of $H_0^+$ if present.
Since $\{\mu=0\}=\{H_0^+=0\}$, the remaining weights at zero are $1+2q/p_0=4/3$ and one.
Before the half units, the weights $W(j)$ for either sign are therefore
\[
\begin{array}{c|cc}
 &j=0&1\le j\le\ell\\\hline
 n=0\text{ original}&4/3&2q^{j-1}\\
 n=0\text{ modified}&1&0\\
 n\ge1&7&7\ind_{\{j<n\}}
\end{array}
\]

Average the signs equally.
At index zero the three rows have coefficients $3/7,3/7,1/7$, so the mean and mean square are $2$ and $7+25/21$.
For $j\ge1$ the last row occurs with nonzero weight only for $n>j$, of total coefficient $q^{j+1}$.
Hence $\av W(j)=q^{j-1}$ and $\av W(j)^2=q^{j-1}+2(1-q)q^{2j-2}$.
Their sums over positive indices are at most $7/6$ and $7/6+7/4$.
The half units occur with coefficients one and $1-p_0/2=4/7$ at zero and $\ell$, respectively.
Their cross terms are $2$ and $q^{\ell-1}\le1/7$, since the modified weight at $\ell$ vanishes.
Consequently we may take
\[
 \begin{aligned}
 \alpha&=2+7/6+1/2+2/7=83/21,\\
 \beta^2&=7+25/21+7/6+7/4+2+1/4+1/7+1/7=191/14.
 \end{aligned}
\]
Since $E_2>3.5113^2$, we have $\Psi\le83/21+191/(28E_2)<4.506<4.510<(E_2-1)/(2\gamma)$.
The result follows from Lemma~\ref{lem:count}.
\hfill$\square$

\section{\texorpdfstring{The case $g=3$}{The case g=3}}\label{sec:three}

\begin{theorem}\label{thm:g3critical}
Let $T$ be an oriented tree of order $t$ with $g=3$.
If $k\ge K(t)$, then $r(T,k)\le(t-1)^k$.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:few} we may assume that the additional leaves are outleaves at $0,j$ and an inleaf at $h-1$, where $2\le j\le h-3$.
Let $D$ be an oriented graph of positive order containing no copy of $T$.
Use $F$ and $U_i$ from Section~\ref{sec:few} and choose the last maximizing index as in Section~\ref{sec:labels}.
Choose the end of each arc counted by $B$ as in Section~\ref{sec:labels}.
The only inleaf is at $h-1$, so a head charge requires $y=h-1$ and $0<R\le1$.
A tail charge requires $L<2$.
If $x>0$ and the tail is charged, then $j$ is the only available position, so $x\le j\le y$ and $L<1$.
By Section~\ref{sec:few}, only the arc to the earliest outneighbor can charge a given tail and only the arc from the latest inneighbor can charge a given head.
Thus we need at most one charge in each direction at a vertex and an extra half unit at labels $0,j,h-1$ by Lemma~\ref{lem:key}.

\smallskip
\noindent\textbf{Case 1.} $w=\min\{j,h-j\}\le140$.
Use the constant thresholds $z_n=r_n/(1+r_n)$ with coefficients $p_n$ and labels $H_n$ from Section~\ref{sec:labels}.
The weights there with $e=1$ cover every head and every tail with $y<j$, since the latter has $x=0$ and $L<1$.
We need to count the remaining tails, for which $H_n(u)\ge j$.

Let $\ell=H_{n+1}(u)$ and $\Delta=z_{n+1}-z_n$.
Increasing the threshold by $\Delta$ subtracts $(b+1)\Delta$ from each sum $\Phi_b(u)$.
If $x>0$, the new sum at $\ell$ is at least that at $x-1$, while the old sum at $\ell$ is at most that at $y$.
Hence $(\ell-j+1)\Delta\le(\ell-x+1)\Delta\le L<1$.
If $x=0$, comparison with the sum at zero gives $\ell\Delta\le L-1+z_n<1+z_n$.
In either case $\ell<j+A_n$, where
\[
 A_n=\left\lfloor 1/\Delta+(1+z_n/\Delta-j)_+\right\rfloor
 =\left\lfloor 3+2r_n+1/r_n+(2+2r_n-j)_+\right\rfloor
\]
and $a_+=\max(a,0)$.
Indeed, $\ell-j+1$ is an integer strictly smaller than the expression inside the first floor.

Later partial sums decrease more as the threshold increases, so $H_{n+1}\le H_n$.
Thus $\{H_n<j\}\subseteq\{H_{n+1}<j+A_n\}$.
Every remaining tail belongs to the larger set but not to the smaller one.
Its charge is therefore bounded by the difference of their indicators.
Here both sets are taken in $V'$.
For $P_n=p_{n-1}/p_n$ and $I_n=[j,j+A_{n-1})$, shifting the index of the larger set yields weight $P_n\ind_{\{\ell<j+A_{n-1}\}}-\ind_{\{\ell<j\}}$ at label $\ell$ of $H_n$.
The mean of $P_n-1$ is zero, since $\sum_n p_nP_n=\sum_n p_{n-1}=1$.
We may therefore subtract $(P_n-1)j/h$ at every middle label without changing the mean contribution at any vertex.
The resulting weight at label $\ell$ is
\[
 C_n(\ell)=(P_n-1)(\ind_{\{\ell<j\}}-j/h)+P_n\ind_{I_n}(\ell).
\]

The first term has mean zero at each label, and its sum of squares over the labels is $(P_n-1)^2j(h-j)/h\le(P_n-1)^2w$.
On $I_n$ the second term changes the square by $P_n(P_n-2(P_n-1)j/h)\le5P_n$ since $0<P_n\le5$.
As $P_n$ takes the values $1/5,1,5$ with coefficients $.5,.4,.1$, we have $\av(P_n-1)^2=1.92$.
It follows that
\[
 \sum_\ell\av C_n(\ell)\le\av A_n
 \quad\text{and}\quad
 \sum_\ell\av C_n(\ell)^2\le1.92w+5\av A_n.
\]
Let $G_n$ be the sum of the remaining weights at a label, including the half units.
The two transfers with $e=1$ use ratios $P_n$ and $p_{n+1}/p_n$.
Before transfer they require at most $1+\lfloor r_n\rfloor$ labels for tails and $1+\lfloor 1/r_n\rfloor$ for heads, since $r_{-n-1}=1/r_n$.
Thus $0\le G_n\le P_n+p_{n+1}/p_n+1/2\le5.7$, and by Section~\ref{sec:labels} its total mean over the labels is at most $2\cdot1.711+1.5=4.922$.
On $I_n$ the weight $C_n$ is a convex combination of $1$ and $P_n$, and outside $I_n$ it is at most $|P_n-1|$.
Since $C_n\le5$, we have $(G_n+C_n)^2\le15.7G_n+C_n^2$.
Using $2E_3>86.5$ and $1.92/(86.5+5)<1/46$, we obtain
\[
 \Psi\le4.922(1+15.7/86.5)+(1+5/86.5)(\av A_n+w/46).
\]
Since $2\le w\le\min\{140,j\}$,
\[
 (2+2r_n-j)_++w/46\le\max\{140/46,2r_n+2/46\}
 =140/46+(2r_n-3)_+.
\]
By symmetry $\av(1/r_n)=\av r_n<1.258$.
Since $2r_n>3$ precisely for $n\ge1$, we have $\av(2r_n-3)_+=2\sum_{n\ge1}p_nr_n-.3<.455$.
Hence $\av A_n+w/46<3+3\cdot1.258+3.5$ and $\Psi<16.71$.

\smallskip
\noindent\textbf{Case 2.} $j,h-j>140$.
Use the construction of Section~\ref{sec:joint} with $q=18$, $\tau=2$ and $\zeta=.251$.
There is just one inner position, so $\theta_b=Z+\lambda T_b$ with $\lambda=\min(1-Z,1-\zeta)$ and $\xi=1/\lambda$.
For $n<0$ omit $\lambda T_b$ at $b\ge h-16$ so that the last sixteen labels have the same threshold when we count head charges.
The thresholds remain nonincreasing in $b$ and nondecreasing in $Z$.

Count tails with $x=0$ at the left end, even if $j$ is exceptional.
For the other tails use Lemma~\ref{lem:pulse} with $\nu=1$, since $0<x\le j\le y$ and $L<1$.
For $n<0$, let $r_*=h-16-j$.
For $\ell<j$ the weight remains zero.
For $\ell\ge j$ the sum of the entries of the sequence in Lemma~\ref{lem:pulse} from $j$ to $\ell$ is now $G(\min\{r,r_*\})$ in place of $G(r)$, where $r=\ell-j+1$.
For $j\le\ell<h-16$ we have $r\le r_*$ and use the same rule as in the lemma.
For the last sixteen labels use list $b=1$, since $R_1<15.5\xi=15.5/(1-\zeta)<125\le r_*$.
In either case, whenever list $b$ is used, we have $R_b\le\min\{r,r_*\}$.
Hence decreasing $i_b$ by one decreases the truncated sum by exactly $\xi$ at $\ell$ and every later label, and by at most $\xi$ elsewhere.
The class inclusions and the exclusion of a charge in the proof of Lemma~\ref{lem:pulse} still hold.
For each label $\ell$, Lemma~\ref{lem:pulse} gives $\av(W(\ell)+cW(\ell)^2)\ge\av W(\ell)\ge0$ for the original weights.
Hence \eqref{eq:pulse} bounds the sum over the earlier labels, whose weights are unchanged.
Each of the last sixteen labels contributes at most $\mu_1+cV_1\le .00271+1.554c$ when $n<0$.

Let $i=\max(n,0)$.
Then $\av 2^i=18/19+(17/19)/8$, so $\av\xi=\av 2^i/(1-\zeta)<1.415$.
Since $\sum_{n<0}p_n=1/19$, the middle weight contributes at most
$(2.8+225/86.5)\av\xi+16(.00271+1.554/86.5)/19<5.41\cdot1.415+.018$
to $\Psi$ before cross terms.

For the end charges use the transfers of Section~\ref{sec:joint} with the following sharper estimates.
For a tail with $x=0$ take $i=\max\{n,0\}$ and $t_i=2^i\Pi/(1-\zeta)$ and move to $i+1$.
For a head take $i=\max\{-n,0\}$ and $t_i=2^i/\zeta$ and move to $-i-1$.
Work in reverse coordinates for heads.
In the chosen coordinates let $\ell$ be the new label, let $d_0$ count the zeros among $a_1,\ldots,a_\ell$ and let $D_r=\sum_{b=0}^r(1-\theta_b)$ before the move.
The old maximum is $L<2$ for a tail and $R\le1$ for a head, since the opposite end has label zero in these coordinates.
In particular $D_\ell-d_0$ is bounded by this maximum.

For tails we have $1-\theta_b(n)\ge1-\theta_b(i)\ge1/t_i$, since $T_b\le1-1/\Pi$.
From $i$ to $i+1$ the factor $1-Z$ halves and $T_b$ does not decrease, so $1-\theta'_b\le(1-\theta_b)/2$.
For heads the old deficit $1-\theta_b$ is the original threshold at $h-b$, at least $z_{-i}=1/t_i$ by monotonicity.
From $-i$ to $-i-1$ this threshold drops by at least $1/(2t_i)$, since the extra term is unchanged or omitted.
Thus \eqref{eq:move} with $e=1$ gives $\ell+1\le2t_i$.
If $i\le1$, then $\ell<16$, so the omission ensures $1-\theta'_b=1/(2t_i)\le(1-\theta_b)/2$ for $0\le b\le\ell$.

For every tail and for heads with $i\le1$, comparison of the new maximum with the new sum at zero now yields
\[
 2d_0\le2\sum_{b=1}^{\ell}(1-\theta'_b)\le D_\ell-(1-\theta_0)<D_\ell.
\]
For heads with $i\le1$, we have $2d_0<D_\ell\le1+d_0$, so $d_0=0$ and $\ell+1\le t_i$.
For tails, $D_\ell<2+d_0$ implies $d_0\le1$ and $\ell+1<3t_i$.

For a tail with $i\le1$, let $p=\min\{\ell,j-1\}$.
No position from $1$ to $p$ is exceptional and $H(v)=0$, whence
\[
 p-d_0\le\sum_{b=1}^p a_b(u)\le\sum_{b=1}^p a_{b+1}(v)
 \le\sum_{b=1}^{p+1}\theta_b\le\sum_{b=0}^p\theta_b.
\]
Thus $(p+1)/t_i\le D_p\le1+d_0\le2$.
Since $\Pi<26$, we have $2t_i<104/(1-\zeta)<141\le j$, forcing $p=\ell$.
Again $2d_0<D_\ell\le1+d_0$ gives $d_0=0$ and $\ell+1\le t_i$.

Thus we need at most $\lfloor t_i\rfloor$ labels at either end when $i\le1$.
For $i\ge2$ we allow $\lfloor3t_i\rfloor$ labels for tails and $\lfloor2t_i\rfloor$ for heads.
For either direction $\sum_{i\ge2}2^ip_i=(17/19)\sum_{i\ge2}9^{-i}=17/(19\cdot72)$.
The tuple defining $\Pi$ is chosen independently of $n$, and $\av\Pi<1.84$ by the proof of Lemma~\ref{lem:pulse}.
The required numbers of initial labels therefore have averages at most
\[
 \frac{1.84}{1-\zeta}\left(\av 2^i+2\sum_{i\ge2}2^ip_i\right)<2.67
 \quad\text{and}\quad
 3\cdot18/19+7p_1+8\sum_{i\ge2}2^ip_i<3.29,
\]
respectively, since heads need only three and seven labels for $i=0,1$.

Thus the combined outer weight has total mean below $5.96$.
The transfers from the two ends go to positive and negative indices, respectively.
At index one the total ratio for tails is $\sum_{n\le0}p_n/p_1=18^2/17<19.1$, and at larger positive indices it is $18$.
The same bounds hold for heads at negative indices.
Let $Y$ be the combined outer weight and $W$ the inner weight at a fixed label.
Since $0\le Y\le19.1$ and $W\le1$, we have $Y^2+2YW\le21.1Y$.
At each label the mean contribution from either end is at most $\sum_n p_n=1$, since a transfer preserves its coefficient in the average.
Thus $\av(Y+W)\le3$ at each of $0,j,h-1$.
Adding half a unit at each of these labels increases the sum of the mean squares by at most $3(1/4+3)=9.75$.
We obtain
\[
 \Psi\le5.41\cdot1.415+.018+5.96(1+21.1/86.5)+1.5+9.75/86.5<16.83.
\]
Since $16.83<(E_3-1)/(2\gamma)$, Lemma~\ref{lem:count} proves the theorem in both cases.
\end{proof}

\section{Proofs of Theorem~\ref{thm:main} and Corollary~\ref{cor:explicit}}\label{sec:final}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $m=t-1$.
If $k<K(t)$, then $r(t,k)\ge r(B_t,k)>r(\PP_t,k)=m^k+1$ by \eqref{eq:compare} and Theorem~\ref{thm:path}.
If $k\ge K(t)$, we show that only $\PP_t$ attains $r(t,k)$.
Let $T$ be an oriented tree of order $t$ and recall that $g=m-s$, where $s$ is its maximum height.
If $g=0$, then $T$ is a directed path and $r(T,k)=m^k+1$ by Theorem~\ref{thm:path}.
If $g=1$, then \eqref{eq:one} and \eqref{eq:compare} yield $r(T,k)\le r(B_t,k)<m^k+1$.
If $g=2$ or $g=3$, then $r(T,k)\le m^k$ by Theorems \ref{g2all} and \ref{thm:g3critical}, respectively.
If $g\ge4$, then $r(T,k)\le m^k$ by Proposition \ref{prop:large}.
Consequently, $r(t,k)=m^k+1$ and $\PP_t$ is the only oriented tree of order $t$ attaining this maximum.
Thus $f(t)=K(t)$, the least positive integer $k$ for which $(t-1)^k\ge(t-2)^{k-1}(t-2+2k)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:explicit}]
Let $b=t-2$ and $k_0=\lfloor\rho b\rfloor+2$.
By the proof of Theorem~\ref{thm:main}, we have $f(t)=K(t)=\lceil x_b\rceil$.
Since $k_0-1\le\rho b+1<x_b<\rho b+2<k_0+1$ by \eqref{eq:rho}, the only possible values of $f(t)$ are $k_0$ and $k_0+1$.
Theorem~\ref{thm:main} shows that the smaller value occurs if and only if $(b+1)^{k_0}\ge b^{k_0-1}(b+2k_0)$.
\end{proof}

The equation defining $x_b$ also yields a more precise estimate of this root.
By \eqref{eq:rho}, $c_b=x_b-\rho b$ lies in $(1,2)$.
Expanding the logarithm and using the boundedness of $c_b$, we obtain
\[
 x_b\log(1+1/b)=\rho+\frac{c_b-\rho/2}{b}+O(b^{-2}).
\]
Exponentiating and substituting $(1+1/b)^{x_b}=1+2\rho+2c_b/b$ and $e^\rho=1+2\rho$, we obtain
\[
 (1+2\rho)(c_b-\rho/2)=2c_b+O(b^{-1}).
\]
Solving for $c_b$ yields $x_b=\rho b+\rho(1+2\rho)/(2(2\rho-1))+O(b^{-1})$ as $b\to\infty$.

\section*{Declaration of competing interest}
The authors declare that they have no known competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.

\section*{\bf\Large Availability of Data and Materials}  
Not applicable.

\section*{Acknowledgments}
This research was supported by National Key R\&D Program of China under grant number 2024YFA1013900, NSFC under grant number 12471327, and Stability Support Program for Basic Research under grant number WZJC202601003.

\end{document}